\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{placeins}

\hypersetup{
  pdftitle={A Zero-Counting Asymptotic and Gaussian Height Law for the Goodspeed Function},
  pdfauthor={Samuel A. Hambleton},
  pdfsubject={Counting zeros of the Goodspeed function}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Zero-Counting for the Goodspeed Function]{A Zero-Counting Asymptotic and Gaussian Height Law \\
for the Goodspeed Function
}

\author{Samuel A. Hambleton}

\date{03 December, 2026}

\subjclass[2020]{Primary 30C15; Secondary 11A41, 33B15, 60B10.}

\keywords{Goodspeed function, complex zero distribution,
zero-counting asymptotic, Gaussian height law,
inverse-Gamma geometry, principal Wilson corridor,
prime-counting identity.}

\begin{document}

\begin{abstract}
We investigate the complex zero distribution of the Goodspeed
function
\[
G(z)=\frac{\sin^2(\pi z)+\sin^2(\pi W(z))}{\pi^2},
\qquad
W(z)=\frac{\Gamma(z)+1}{z},
\]
whose positive real zeros are precisely $1$ and the primes.
We prove that the total number of zeros in the vertical strip
$3\le\Re z\le N$, counting non-real zeros with their
holomorphic multiplicities and each real prime once, satisfies
\[
\mathcal N_G^{\mathrm{all}}(N)
=
\sqrt{\frac8\pi}\,
\frac{\Gamma(N)}{\sqrt N}\log N
+
O\left(\frac{\Gamma(N)}N\log N\right)
\]
as $N\to\infty$ through the positive integers.
The signed imaginary parts, normalized by $\sqrt N$,
converge in distribution to the standard Gaussian law;
the corresponding upper-half-plane distribution is
half-normal. Almost all non-real zeros lie in the final
vertical unit strip, and the proportion of nonsimple zeros
tends to zero.

We also construct a principal near-real divisor using the
increasing inverse branch of $W$ and establish an exact
counting identity involving the prime-counting function.
Although this principal population grows factorially, its
proportion among the complete upper divisor tends to zero
at the rate $1/(\sqrt N\log N)$.
The proofs combine exact phase straightening, global
inverse-Gamma geometry and quantitative exhaustion of
the zero divisor. No prime-density theorem or assumption
concerning the Riemann hypothesis is required.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:introduction}

On the regular domain
\[
 \Omega_G=\mathbb C\setminus\{0,-1,-2,\ldots\},
\]
the Goodspeed function is defined by
\[
 W(z)=\frac{\Gamma(z)+1}{z},
 \qquad
 G(z)=\frac{\sin^2(\pi z)+\sin^2(\pi W(z))}{\pi^2}.
\]
Its positive real zeros are exactly $1$ and the rational
primes, each with multiplicity two. This arithmetic
property follows from Wilson's theorem. 
The trigonometric realization of Wilson's theorem used
here has earlier precedents. MathOverflow user Agno discussed the
Wilson--Gamma quotient in a prime-detection construction
in 2011 \cite{Agno}. In a 2014 addition to a MathOverflow
question originally posted in 2013, Georgi Guninski
displayed the sum of squares defining $\pi^2G$
\cite{GuninskiMO}. Subsequently, Georgi and Stefcho
Guninski examined the function in the complex plane,
giving a numerical example of a nonreal zero and
recording the elementary relation
\[
\sin(\pi W(z))=\pm i\sin(\pi z)
\]
at its complex zeros \cite{GuninskiNote}.
These observations precede the present investigation,
whose principal concern is the asymptotic enumeration
and distribution of the complete complex zero divisor.

Earlier work developed classification coordinates, canonical left-tail
geometry and arithmetic nodal-wave interpretations of the
same function \cite{HambletonGoodspeed}.

The present paper studies the number and distribution of
its complex zeros in positive vertical strips. We prove
that the complete upper zero count has a precise
factorial-scale asymptotic, that the imaginary parts have
a half-normal limiting distribution, and that almost all
counted upper zeros lie in the final vertical unit strip.
We also construct a distinguished near-real divisor with
an exact arithmetic count. Although this principal
population itself grows factorially, its proportion
among the complete divisor tends to zero at an explicit
rate.

\paragraph{The complete zero divisor.}
For integers $N\ge3$, write
\[
 \mathcal N_G^+(N)
 =
 \sum_{\substack{
 G(t)=0\\
 3\le\Re t \le N,\ \Im t >0}}
 m_G(t)+\pi(N)-1,
\]
where $m_G(t)$ is the holomorphic zero multiplicity
and $\pi(N)$ is the number of primes at most $N$.
Both vertical boundary lines are included.
The added term counts each real prime in $[3,N]$ once,
rather than with its multiplicity two. The sum is finite,
as shown in Section~\ref{sec:phase-straightening}.

Our first main result gives the asymptotic directly for
this complete count. As $N\to\infty$ through the positive
integers,
\[
 \mathcal N_G^+(N)
 =
 \sqrt{\frac2\pi}\,
 \frac{\Gamma(N)}{\sqrt N}\log N
 +
 O\left(\frac{\Gamma(N)}N\log N\right).
\]
This is Theorem~\ref{thm:distribution-complete-count}.
Since $\Gamma(N)=(N-1)!$, the formula describes
factorial growth with relative error $O(N^{-1/2})$.
It counts every upper non-real zero in the specified
strip, with multiplicity, independently of any original
Type or Family assignment.

The second main result describes where these zeros lie
vertically. For every fixed $M>0$,
\[
 \frac{1}{\mathcal N_G^+(N)}
 \displaystyle
 \sum_{\substack{
 G(t)=0\\
 3\le\Re t \le N\\
 0<\Im t \le M\sqrt N}}
 m_G(t)
 =
 \operatorname{erf}\left(\frac M{\sqrt2}\right)
 +O_M(N^{-1/2}).
\]
Thus, after scaling the heights by $\sqrt N$, the
multiplicity-weighted empirical measures converge
weakly to the half-normal probability measure, whose
density is
\[
 \sqrt{\frac2\pi}\,e^{-t^2/2},
 \qquad t\ge0.
\]
Equivalently, the limiting proportion below height
$M\sqrt N$ is
\[
 \sqrt{\frac2\pi}\int_0^M e^{-t^2/2}\,dt.
\]
Theorem~\ref{thm:distribution-height-law} also gives the
complementary tail law. The real-prime contribution has
vanishing normalized weight; normalizing the non-real
height measures by their exact total multiplicity
$\mathcal N_G^+(N)-\pi(N)+1$ gives the same limit.

Complex conjugation gives a corresponding two-sided
counting theorem. When non-real zeros in both
half-planes are counted with their holomorphic
multiplicities, and each real prime is counted
once, the total number of zeros in the strip
$3\le\Re z\le N$ satisfies
\[
\mathcal N_G^{\mathrm{all}}(N)
=
\sqrt{\frac8\pi}\,
\frac{\Gamma(N)}{\sqrt N}\log N
+
O\left(
\frac{\Gamma(N)}N\log N
\right).
\]
Moreover, the signed imaginary parts, divided by
$\sqrt N$, converge in distribution to the
standard normal law with density
\[
\frac1{\sqrt{2\pi}}e^{-t^2/2},
\qquad t\in\mathbb R.
\]
Thus the half-normal law for upper zeros becomes
an ordinary Gaussian law when conjugate zeros
are included. Both conclusions follow from the
upper-half-plane theorems without any additional
prime-distribution hypothesis (Corollary~\ref{cor:two-sided-count}).

There is strong horizontal concentration as well.
The upper non-real zeros in
\[
 N-1<\Re z\le N
\]
have count with ratio $1+O(N^{-1})$ to
$\mathcal N_G^+(N)$
(Corollary~\ref{cor:distribution-last-strip}).
Moreover, the total multiplicity of nonsimple upper
non-real zeros is an $O(N^{-1/2})$ proportion of the
complete count
(Corollary~\ref{cor:distribution-simplicity}).
These statements give asymptotic concentration and
simplicity without asserting that every zero eventually
has either property.

\paragraph{The principal near-real divisor.}
A second counting law concerns a narrowing region near
the positive real axis. For a sufficiently large
absolute threshold $X_0$, define
\[
 \mathcal T
 =
 \left\{x+iy:x\ge X_0,\quad
 0<|y|\le\frac1{3W'(x)}\right\}.
\]
Section~\ref{sec:principal-wilson-corridor} constructs principal inverse-Wilson cells
near the increasing real branch of $W$ and proves
that their non-real zeros exhaust this corridor.
Each sufficiently large integer Wilson level has
one of two outcomes: a noninteger real anchor produces
one simple upper principal zero and its conjugate,
while a prime anchor produces the corresponding
real double zero.

For sufficiently large integer endpoints $K<N$,
let $T(K,N)$ count the upper non-real zeros in
$\mathcal T$ with $K<\Re z\le N$, with multiplicity.
The exact counting law is
\[
 T(K,N)+\pi(N)-\pi(K)
 =
 \lfloor W(N)\rfloor-\lfloor W(K)\rfloor.
\]
Theorem~\ref{thm:corridor-exact-count} establishes this
identity by counting integer Wilson levels and
controlling their geometric endpoints. In particular,
non-real corridor zeros do not cross the sufficiently
far-right integer vertical boundaries.

For fixed sufficiently large $K$, the principal count
is asymptotic to $\Gamma(N)/N$. Its proportion among
all counted zeros has the more precise scale
\[
 T(K,N)\sim\frac{\Gamma(N)}N,
 \qquad
 \frac{T(K,N)}{\mathcal N_G^+(N)}
 \sim
 \sqrt{\frac\pi2}\,\frac1{\sqrt N\log N}.
\]
Corollary~\ref{cor:corridor-relative-size} also provides
a relative $O_K(N^{-1/2})$ error for the second formula.
Thus the complete divisor is larger than the principal
divisor by a factor of order $\sqrt N\log N$.

Figure~\ref{fig:intro-principal-corridor} illustrates the narrowing principal
Wilson corridor. The scale $1/W'(x)$ is a uniform upper height scale:
principal zeros associated with anchors very close
to integers can lie substantially closer to the
real axis. The analytic principal divisor is not
identified here with the original Family $(-i)$
or Type~1 divisor; that coincidence remains a
separate classification problem.

\begin{figure}[tbp]
\centering
\includegraphics[width=0.85\textwidth]{GzerosCorridor.pdf}
\caption{The narrowing principal Wilson corridor,
bounded by $y=\pm(3W'(x))^{-1}$.
The vertical coordinate has been magnified by
a factor of $10^3$ for visibility.
The plotted range illustrates the shape of the
analytic corridor; it does not assert an
effective threshold for the corridor-exhaustion
theorem of Section~\ref{sec:principal-wilson-corridor}.}
\label{fig:intro-principal-corridor}
\end{figure}

\paragraph{Relation to prime counting.}
The real arithmetic divisor motivates a connection
with prime counting. The exact corridor identity
expresses $\pi(N)-\pi(K)$ as a deficit between an
integer Wilson-level count and a non-real principal
count. Both counts grow factorially, whereas their
difference is at most $N$. The estimates proved here
do not control that much smaller arithmetic deficit
independently. In particular, this paper does not
prove the prime number theorem
$\pi(x)\sim x/\log x$ or improve existing prime-density
estimates. The zero-counting and corridor arguments
use neither a prime-density theorem nor a
Riemann-hypothesis assumption.

\paragraph{Method and numerical checks.}
The proof begins with an exact trigonometric
straightening of high zeros into integer-preimage
equations for two corrected analytic phase
coordinates. A holomorphic logarithm of
$\Gamma(z)/z$ is univalent on $\Re z>3$ and supplies
global inverse branches for the required logarithmic
lifts. Uniform Rouch\'e estimates match large targets,
while Jensen estimates control the remaining
small-target and low-height populations. This
exhaustion is essential: a construction of many
inverse branches alone would not count the complete
divisor.

The leading term is then obtained by summing Gamma
amplitudes over lifted phase levels. On the height
scale $y=t\sqrt N$, the normalized Gamma modulus
approaches $e^{-t^2/2}$, producing both the leading
constant and the half-normal height law.
The principal corridor requires a separate local
inverse-Wilson construction near the increasing
real branch. Strict cell-boundary inequalities
give its regular degree-one components and exact
integer-level count. All analytic ingredients
needed for these counting arguments are proved
in the paper.

Section~\ref{sec:numerical-examples} reports validated finite zero counts
supported by replayable complex interval-arithmetic
certificates. It compares the counts with the
leading asymptotic and a Gamma phase-amplitude proxy.
The proxy values are high-precision numerical
estimates, distinct from the certified integer
counts. Their strong finite agreement motivates
questions about sharper remainders but is not an
input to the asymptotic proofs.

The early configuration in $3\le\Re z\le5$ provides
a concrete illustration of the non-real geometry
(Figure~\ref{fig:intro-strip-three-five}).
This finite example is separate from the eventual
corridor theorem and requires no original Type
assignment.

\begin{figure}[tbp]
\centering
\includegraphics[width=0.49\textwidth]{Fig2first.pdf} \ \includegraphics[width=0.49\textwidth]{Fig2second.pdf}
\caption{Upper-half-plane zeros of the Goodspeed function in the strip \\
\(3\le\Re z\le5\), with a magnification of the near-real region. The eight upper non-real zeros are marked by blue circles, and the real prime zeros at \(3\) and \(5\) by black squares. The numerical locations are obtained by high-precision root refinement; completeness of the displayed zero count follows from the validated computations described in Section \ref{sec:numerical-examples}. No original Type or Family assignments are indicated.}
\label{fig:intro-strip-three-five}
\end{figure}

The paper is organized as follows. Section~\ref{sec:phase-straightening} establishes
exact phase straightening. Section~\ref{sec:global-inverse-geometry} constructs the
global inverse branches and uniform large-target
matching, and Section~\ref{sec:exhaustion} controls the exceptional
populations. Section~\ref{sec:asymptotic-zero-distribution} proves the complete counting
asymptotic, height law and concentration results.
Section~\ref{sec:principal-wilson-corridor} develops the principal corridor and compares
its exact count with the complete divisor.
Section~\ref{sec:numerical-examples} presents numerical examples and further
questions.
 
\section{Exact phase straightening}
\label{sec:phase-straightening}

\subsection{The Goodspeed function and its zero divisor}
\label{subsec:phase-zero-divisor}
On $\Omega_G =\mathbb C\setminus\{0,-1,-2,\ldots\}$, put
\begin{equation}\label{eq:phase-goodspeed}
 W(z)=\frac{\Gamma(z)+1}{z},\qquad
 G(z)=\frac{\sin^2(\pi z)+\sin^2(\pi W(z))}{\pi^2}.
\end{equation}
Both functions are holomorphic on $\Omega_G$. For
$\varepsilon\in\{1,-1\}$ define
\begin{equation}\label{eq:phase-sheet-factors}
 f_\varepsilon(z)=\sin(\pi W(z))-\varepsilon i\sin(\pi z),
 \qquad \pi^2G(z)=f_+(z)f_-(z).
\end{equation}
We also write $S(z)=\sin(\pi W(z))/\sin(\pi z)$ wherever the quotient
is defined. Thus a non-real zero lies on exactly one sheet $S=\varepsilon i$:
the two factors in \eqref{eq:phase-sheet-factors} could vanish together
only if $\sin(\pi z)=0$.

The arithmetic real divisor was identified in \cite{HambletonGoodspeed}.
We recall the short argument, including its multiplicities.

\begin{lemma}\label{lem:phase-real-divisor}
The positive real zeros of $G$ are precisely $\{1\}\cup\mathbb P$,
where $\mathbb P$ is the set of rational primes. Each is a double zero of
$G$ and a simple zero of each $f_\varepsilon$.
\end{lemma}
\begin{proof}
For $x>0$ both summands in $\pi^2G(x)$ are nonnegative. A zero must
therefore be an integer $n\ge1$ with $W(n)\in\mathbb Z$. For $n\ge2$,
Wilson's theorem and its converse give
\[
 W(n)=\frac{(n-1)!+1}{n}\in\mathbb Z
 \quad\Longleftrightarrow\quad n\in\mathbb P,
\]
while $W(1)=2$. At any such real zero $a$, Taylor expansion gives
\begin{equation}\label{eq:phase-real-multiplicity}
 G(a+h)=\bigl(1+W'(a)^2\bigr)h^2+O(h^3).
\end{equation}
Here $W'(a)$ is real, so the leading coefficient is positive.
Moreover
$$f_\varepsilon'(a)=\pi(-1)^{W(a)}W'(a)-\varepsilon i\pi(-1)^a$$
is nonzero.
\end{proof}

For integers $N\ge3$, let
\begin{equation}\label{eq:phase-counting-function}
 \mathcal N_G^+(N)=
 \sum_{\substack{G(t)=0\\3\le\Re t\le N,\ \Im t > 0}}
       m_G(t)+\pi(N)-1,
\end{equation}
where $m_G$ denotes holomorphic zero multiplicity and $\pi(N)$ is the
number of primes at most $N$. Both vertical boundary lines are included;
each real prime in $[3,N]$ has weight one, rather than its multiplicity two.
The sum is finite. Indeed, Euler's Gamma integral and log-convexity give, for
$3\le x\le N$ and $y>0$,
\[
 |\Gamma(x+iy)|\le\Gamma(x)\le\Gamma(N),\qquad
 |W(x+iy)|\le\frac{\Gamma(N)+1}{y}.
\]
Here the log-convex endpoint bound uses $\Gamma(3)\le\Gamma(N)$.
If $y>\sqrt{\Gamma(N)+1}$, then $|W(x+iy)|<y$, and
\[
 |\sin(\pi W(x+iy))|\le\sinh(\pi|W(x+iy)|)
 <\sinh(\pi y)\le|\sin(\pi(x+iy))|.
\]
The first inequality follows by absolute summation of the sine series.
There are consequently no zeros above this height, and discreteness on
the remaining compact rectangle proves finiteness.

The count \eqref{eq:phase-counting-function} concerns the complete divisor.
It requires neither the original Type~1/Type~2 classification nor any
conjecture about its completeness. We use $s\in\{1,-1\}$ for the analytic
factor label below, reserving $\mu$ for the original Family parameter.

\subsection{An exact high-half-plane factorization}
\label{subsec:phase-high-factorization}
Set
\begin{equation}\label{eq:phase-threshold}
 h_0=\frac{\log(1+\sqrt2)}{\pi},\qquad
 r_0=3-2\sqrt2=e^{-2\pi h_0},\qquad
 \mathbb H_{h_0}=\{z:\Im z>h_0\}.
\end{equation}
For $|u|<r_0$, define
\begin{equation}\label{eq:phase-rho}
 \alpha(u)=
 \frac{2}{1-4u+u^2+(1-u)\sqrt{1-6u+u^2}},
\end{equation}
where the square root is the holomorphic branch equal to $1$ at $u=0$.
Let $\ell$ be the holomorphic logarithm of $\alpha$ normalized by $\ell(0)=0$.
The existence of these branches is included in the following proof.

\begin{proposition}\label{prop:phase-high-factorization}
The function
\begin{equation}\label{eq:phase-auxiliary}
 \mathscr A(z)=z+\frac{\ell(e^{2\pi iz})}{2\pi i}
 \qquad(z\in\mathbb H_{h_0})
\end{equation}
is holomorphic and satisfies
\begin{equation}\label{eq:phase-auxiliary-identities}
 \cos(2\pi\mathscr A(z))=\cos(2\pi z)-2,
 \qquad \Im\mathscr A(z)>0.
\end{equation}
Moreover,
\begin{equation}\label{eq:phase-cosine-factorization}
 G(z)=-\frac1{\pi^2}
 \cos\bigl(\pi(W(z)+\mathscr A(z))\bigr)
 \cos\bigl(\pi(W(z)-\mathscr A(z))\bigr),
\end{equation}
and the two cosine factors have no common zero in $\mathbb H_{h_0}$.
\end{proposition}
\begin{proof}
The zeros of $P(u)=1-6u+u^2$ are $r_0$ and $3+2\sqrt2$.
Thus its normalized square root is holomorphic on $|u|<r_0$.
Writing $D(u)=1-4u+u^2$, the identity
\begin{equation}\label{eq:phase-discriminant}
 D(u)^2-(1-u)^2P(u)=4u^2
\end{equation}
shows that the denominator in \eqref{eq:phase-rho} cannot vanish for
$u\ne0$; at zero it equals $2$. Hence $\alpha$ is holomorphic and nonzero
on this disk, with $\alpha(0)=1$. The normalized logarithm $\ell$ therefore
exists uniquely there.

Algebraic substitution, or rationalization using
\eqref{eq:phase-discriminant}, gives
\begin{equation}\label{eq:phase-rho-quadratic}
 u^2\alpha(u)^2-D(u)\alpha(u)+1=0.
\end{equation}
For $u=e^{2\pi iz}$ and $v=e^{2\pi i\mathscr A(z)}=u\alpha(u)$ this becomes
$v+v^{-1}=u+u^{-1}-4$, proving the cosine identity.
Also $\ell(u)=O(u)$ at zero, so $\mathscr A(z)-z\to0$ uniformly as
$\Im z\to\infty$.

If $\Im\mathscr A(z)=0$, the cosine identity would imply
$\cos(2\pi z)\in[1,3]$. For $y=\Im z>0$, a real value of
$\cos(2\pi z)$ is $\pm\cosh(2\pi y)$. Its absolute value is greater
than $3$ when $y>h_0$, since $\cosh(2\pi h_0)=3$.
Thus $\Im\mathscr A$ never vanishes. Its positivity at large heights
and connectedness of $\mathbb H_{h_0}$ prove its positivity everywhere.

Finally,
\[
 \cos\bigl(\pi(W+\mathscr A)\bigr)
 \cos\bigl(\pi(W-\mathscr A)\bigr)
 =\tfrac12\{\cos(2\pi W)+\cos(2\pi z)-2\}=-\pi^2G.
\]
If both factors vanished, their arguments divided by $\pi$ would be
half-integers, giving $2\mathscr A\in\mathbb Z$. This contradicts
$\Im\mathscr A>0$.
\end{proof}

\subsection{Corrected phase coordinates}
\label{subsec:phase-corrected-coordinates}
For $s\in\{1,-1\}$ put
\begin{equation}\label{eq:phase-coordinates}
 \begin{split}
 \phi_s(z)&=z-sW(z)-\tfrac12,\qquad
 \delta(z)=\mathscr A(z)-z,\\
 \Phi_s(z)&=\phi_s(z)+\delta(z)
          =\mathscr A(z)-sW(z)-\tfrac12.
 \end{split}
\end{equation}

\begin{proposition}\label{prop:phase-integer-preimages}
On $\mathbb H_{h_0}$,
\begin{equation}\label{eq:phase-sine-factorization}
 G(z)=-\frac1{\pi^2}\prod_{s=\pm1}\sin\bigl(\pi\Phi_s(z)\bigr).
\end{equation}
Every zero $z_0$ there determines a unique pair
$(s,k)\in\{1,-1\}\times\mathbb Z$ with $\Phi_s(z_0)=k$, and
\begin{equation}\label{eq:phase-multiplicity}
 m_G(z_0)=\operatorname{ord}_{z_0}(\Phi_s-k).
\end{equation}
Its sine-sheet sign is
\begin{equation}\label{eq:phase-sheet-sign}
 S(z_0)=is(-1)^k.
\end{equation}
\end{proposition}
\begin{proof}
For each sign,
$\sin(\pi\Phi_s)=-\cos(\pi(\mathscr A-sW))$.
Multiplying these identities and using
\eqref{eq:phase-cosine-factorization} proves
\eqref{eq:phase-sine-factorization}. The zeros of sine are exactly the
integers. Both equations could hold only if
$$\Phi_++\Phi_-=2\mathscr A-1\in\mathbb Z ,$$ which is impossible.
The other factor is therefore nonzero at $z_0$, and sine has a simple
zero at $k$. This proves \eqref{eq:phase-multiplicity}.

The double-angle identity yields
$\cos^2(\pi\mathscr A)=-\sin^2(\pi z)$. Since $\sin(\pi z)$ is nonzero
in $\mathbb H_{h_0}$, their ratio is a holomorphic function with square
$-1$. Its value is $-i$, as follows at $z=iy$ when $y\to\infty$ from
$\mathscr A(z)-z\to0$. Hence
\begin{equation}\label{eq:phase-half-angle}
 \cos(\pi\mathscr A(z))=-i\sin(\pi z).
\end{equation}
At $\Phi_s(z_0)=k$ one has $sW(z_0)=\mathscr A(z_0)-k-1/2$.
Consequently
\[
 \sin(\pi W(z_0))
 =s(-1)^{k+1}\cos(\pi\mathscr A(z_0))
 =is(-1)^k\sin(\pi z_0),
\]
which proves \eqref{eq:phase-sheet-sign}.
\end{proof}

In particular, the pair $(s,k)$ determines the sine-sheet
invariant
\[
\varepsilon(z_0):=-iS(z_0)=s(-1)^k.
\]
The sign $s$ is an analytic factor label and does not, by
itself, determine membership in any of the original
Goodspeed classification families. Equation~\eqref{eq:phase-multiplicity}
also permits critical integer preimages; simplicity requires
$\Phi_s'(z_0)\ne 0$.

The elementary trigonometric origin of the coordinates
$\phi_s$ is worth recording. Since
\[
sW(z)=z-\phi_s(z)-\frac12,
\]
we have
\[
\begin{aligned}
\sin(\pi W(z))
&=s\sin(\pi sW(z))\\
&=-s\cos\bigl(\pi(z-\phi_s(z))\bigr).
\end{aligned}
\]
Consequently, wherever $S$ is defined,
\begin{equation}\label{eq:phase-straightening}
S(z)
=-s\left\{
\cot(\pi z)\cos(\pi\phi_s(z))
+\sin(\pi\phi_s(z))
\right\}.
\end{equation}
In particular, on the integer level set
$\phi_s(z)=k\in\mathbb Z$,
\[
S(z)=s(-1)^{k+1}\cot(\pi z).
\]
Since $\cot(\pi z)\to-i$ uniformly as
$\Im z\to+\infty$, it follows that
\[
S(z)\longrightarrow is(-1)^k
\]
along such integer level sets.

Thus the equations
\[
\phi_s(z)=k,\qquad s\in\{\pm1\},\quad k\in\mathbb Z,
\]
provide a natural analytic lattice skeleton for the
high-half-plane zero geometry. The corrected coordinates
$\Phi_s=\phi_s+\delta$ replace these asymptotic relations
with the exact integer-preimage equations
$\Phi_s(z)=k$.

This construction is independent of any conjectural
classification of the non-real zeros of $G$.

\subsection{Quantitative phase straightening}
\label{subsec:phase-quantitative}
\begin{lemma}\label{lem:phase-correction-bounds}
Uniformly in $\Re z$, for $y=\Im z\ge1/2$,
\begin{equation}\label{eq:phase-delta-bound}
 |\delta(z)|\le\frac8\pi e^{-2\pi y}.
\end{equation}
For every integer $r\ge1$ and $y\ge1$,
\begin{equation}\label{eq:phase-delta-derivatives}
 |\delta^{(r)}(z)|
 \le\frac8\pi e^{\pi/2}4^r r!e^{-2\pi y}.
\end{equation}
\end{lemma}
\begin{proof}
Fix $0<r_1\le1/16$ and $|u|\le r_1$. On $|v-1|=8r_1$, write
\[
 u^2v^2-D(u)v+1=(1-v)+4uv+u^2v(v-1).
\]
The last two terms have modulus at most
\[
 4r_1(1+8r_1)+8r_1^3(1+8r_1)
 \le\frac{387}{64}r_1<8r_1.
\]
Rouch\'e's theorem gives exactly one root inside the circle. Continuation
from $u=0$ identifies this root with $\alpha(u)$. Taking $r_1=|u|$ gives
$|\alpha(u)-1|<8|u|$ for $0<|u|\le1/16$.
The normalized logarithm there agrees with the power-series logarithm
about $1$, so
\[
 |\ell(u)|\le\frac{|\alpha(u)-1|}{1-|\alpha(u)-1|}
 \le\frac{8|u|}{1-8|u|}\le16|u|.
\]
For $y\ge1/2$, $|e^{2\pi iz}|\le e^{-\pi}<1/16$.
The last inequality follows from $\pi>3$ and
$$\sum_{j=0}^4 3^j/j!=131/8>16 .$$
Substitution into \eqref{eq:phase-auxiliary} proves
\eqref{eq:phase-delta-bound}. For $y\ge1$, the closed disk of radius
$1/4$ about $z$ lies above height $1/2$. On that disk the bound is at
most $(8/\pi)e^{\pi/2}e^{-2\pi y}$. Cauchy's derivative estimate gives
\eqref{eq:phase-delta-derivatives}.
\end{proof}

Differentiating \eqref{eq:phase-coordinates} gives the exact identity
\begin{equation}\label{eq:phase-first-derivative}
 \Phi_s'(z)=1-sW'(z)+\delta'(z).
\end{equation}
More generally, $\Phi_s^{(r)}-\phi_s^{(r)}=\delta^{(r)}$ for $r\ge0$.
The corrected equations are thus exponentially small perturbations of
the integer skeleton equations, uniformly in the horizontal direction.
These are estimates in the phase coordinates; converting them into
zero-displacement bounds requires inverse-derivative control, developed
in Section~\ref{sec:global-inverse-geometry}.

\subsection{Counting through corrected phase coordinates}
\label{subsec:phase-counting}
\begin{proposition}\label{prop:phase-argument-principle}
Let $U$ be a bounded finitely connected domain with piecewise
$C^1$ boundary, $\overline U\subset\mathbb H_{h_0}$, and
$G\ne0$ on $\partial U$. With the positive boundary orientation,
\begin{equation}\label{eq:phase-argument-principle}
 \begin{split}
 N_G( U )
 &:=\frac1{2\pi i}\oint_{\partial U}\frac{G'(z)}{G(z)}\,dz\\
 &=\frac1{2i}\sum_{s=\pm1}
   \oint_{\partial U}\Phi_s'(z)
                    \cot\bigl(\pi\Phi_s(z)\bigr)\,dz,
 \end{split}
\end{equation}
where $N_G(U)$ counts all zeros in $U$ with multiplicity.
Equivalently,
\begin{equation}\label{eq:phase-preimage-count}
 N_G(U)=\sum_{s=\pm1}\sum_{k\in\mathbb Z}
   \sum_{\substack{z\in U \\\Phi_s(z)=k}}
        \operatorname{ord}_z(\Phi_s-k).
\end{equation}
\end{proposition}
\begin{proof}
The function $G$ is holomorphic near $\overline U$. Its exact
factorization and logarithmic differentiation give, away from its zeros,
\[
 \frac{G'}G=\pi\sum_{s=\pm1}\Phi_s'\cot(\pi\Phi_s).
\]
The argument principle proves \eqref{eq:phase-argument-principle}.
Proposition~\ref{prop:phase-integer-preimages} proves
\eqref{eq:phase-preimage-count}, including multiplicities. All sums are
finite, since the coordinates are bounded on $\overline U$ and
$G$ has finitely many zeros there.
\end{proof}

The identity counts the high divisor with its usual holomorphic
multiplicities. The region below $h_0$ and the real-prime convention in
\eqref{eq:phase-counting-function} require separate accounting.

On $\Re z>0$, introduce
\begin{equation}\label{eq:phase-gamma-logarithm}
 L(z)=\log\Gamma(z)-\log z,
 \qquad L'(z)=\psi(z)-\frac1z,
\end{equation}
where $\log\Gamma$ is the holomorphic logarithm real on the positive
axis, $\log z$ has the same normalization, and $\psi=\Gamma'/\Gamma$.
These logarithms exist because the right half-plane is simply connected
and both $\Gamma$ and $z$ are nonzero there.
In particular, $\log\Gamma$ is not a pointwise reduction of the
argument of $\Gamma$ to a principal interval. Since $W=e^L+1/z$,
the exact equation $\Phi_s(z)=k$ becomes
\begin{equation}\label{eq:phase-gamma-targets}
 e^{L(z)}+\frac1z-s\mathscr A(z)=-s\bigl(k+\tfrac12\bigr)
 \qquad(\Re z>0,\ \Im z>h_0).
\end{equation}
Thus the corrected integer lattice becomes a real half-integer target
lattice for the Gamma exponential, with an explicit holomorphic
perturbation. Section~\ref{sec:global-inverse-geometry} develops the inverse-branch geometry needed to
organize these targets and compare their preimages uniformly.

\section{Global inverse-branch geometry}
\label{sec:global-inverse-geometry}

We begin with the exact target equation
\eqref{eq:phase-gamma-targets}. The principal analytical point is that
the logarithmic Gamma coordinate has a globally defined inverse on
a sufficiently large region. This permits a uniform treatment of the
different logarithmic lifts of a real half-integer target.

\subsection{The logarithmic Gamma coordinate}
\label{subsec:inverse-logarithmic-coordinate}

Retaining the logarithmic branches fixed in Section~\ref{sec:phase-straightening}, put
\begin{equation}\label{eq:inverse-basic-notation}
 F(z)=e^{L(z)}=\frac{\Gamma(z)}{z},\qquad
 q(z)=L'(z)=\psi(z)-\frac1z,\qquad
 \mathcal R_3=\{z:\Re z>3\}.
\end{equation}
We use the classical Gamma product and digamma identities recorded in
\cite[Sections~5.8, 5.9 and~5.15]{DLMF}. All estimates required below
are derived explicitly.

\begin{lemma}\label{lem:inverse-digamma-bounds}
For $z=x+iy$ with $x\ge3$,
\begin{align}
 \Re q(z)
 &\ge \psi(x)-\frac1x
 >\log x-\frac2x>\frac13,
 \label{eq:inverse-positive-derivative}\\
 \Re q(z)
 &\le \log\sqrt{x^2+y^2}+\frac1x,
 \label{eq:inverse-real-upper}\\
 |q'(z)|
 &\le \frac1x+\frac2{x^2}\le\frac59.
 \label{eq:inverse-second-derivative}
\end{align}
For $y>0$ one also has
\begin{equation}\label{eq:inverse-imaginary-derivative}
 0<\Im q(x+iy)
 \le \arctan(y/x)+\frac{2y}{x^2+y^2}
 \le\frac{\pi}{2}+\frac1x<2.
\end{equation}
\end{lemma}

\begin{proof}
For real $x>0$, the digamma integral gives
\[
 \psi(x)=\log x-
 \int_0^\infty
 \left(\frac1{1-e^{-t}}-\frac1t\right)e^{-xt}\,dt.
\]
The expression in parentheses lies strictly between zero and one.
Consequently
\begin{equation}\label{eq:inverse-real-digamma}
 \log x-\frac1x<\psi(x)<\log x.
\end{equation}
The convergent digamma series yields
\begin{align*}
 \Re\psi(x+iy)
 &=\psi(x)+
 \sum_{n=0}^\infty
 \frac{y^2}{(x+n)((x+n)^2+y^2)},\\
 \Im\psi(x+iy)
 &=\sum_{n=0}^\infty
 \frac{y}{(x+n)^2+y^2}.
\end{align*}
The first sum is nonnegative, while
$\Re(1/z)\le1/x$. This proves the first inequality in
\eqref{eq:inverse-positive-derivative}. The remaining inequalities
follow from \eqref{eq:inverse-real-digamma} and
$\log3-2/3>1/3$.

For the upper bound, the positive function
$y^2/[t(t^2+y^2)]$ decreases with $t>0$. Hence
\[
 \sum_{n=0}^\infty
 \frac{y^2}{(x+n)((x+n)^2+y^2)}
 \le
 \frac1x+\int_x^\infty\frac{y^2}{t(t^2+y^2)}\,dt
 =
 \frac1x+\frac12\log(1+y^2/x^2).
\]
Together with $\psi(x)<\log x$ and $\Re(1/z)>0$, this proves
\eqref{eq:inverse-real-upper}.

When $y>0$, comparison of the second series with its integral gives
\[
 \Im q(x+iy)
 =
 \sum_{n=0}^\infty\frac{y}{(x+n)^2+y^2}
 +\frac{y}{x^2+y^2}
 \le
 \arctan(y/x)+\frac{2y}{x^2+y^2}.
\]
This proves \eqref{eq:inverse-imaginary-derivative}.

Finally,
\[
 q'(z)=\sum_{n=0}^\infty\frac1{(z+n)^2}+\frac1{z^2}.
\]
Absolute convergence and integral comparison imply
\[
 |q'(z)|
 \le \sum_{n=0}^\infty\frac1{(x+n)^2}+\frac1{x^2}
 \le\frac1x+\frac2{x^2},
\]
as asserted.
\end{proof}

\begin{proposition}\label{prop:inverse-logarithmic-range}
The function $L$ is univalent on $\mathcal R_3$, and
\begin{equation}\label{eq:inverse-image-inclusion}
 \mathcal P:=\{w:\Re w>0\}\subset L(\mathcal R_3).
\end{equation}
Moreover, for $z_1,z_2\in\mathcal R_3$,
\begin{equation}\label{eq:inverse-colipschitz}
 |L(z_2)-L(z_1)|\ge\frac13|z_2-z_1|.
\end{equation}
\end{proposition}

\begin{proof}
The domain $\mathcal R_3$ is convex. For distinct points in it,
\[
 \frac{L(z_2)-L(z_1)}{z_2-z_1}
 =
 \int_0^1q(z_1+t(z_2-z_1))\,dt
\]
has real part greater than $1/3$, by
\eqref{eq:inverse-positive-derivative}.
This proves both injectivity and \eqref{eq:inverse-colipschitz}.

To prove the range assertion, write $L=U+iV$. For every fixed
$x\ge3$,
\[
 V(x,0)=0,\qquad V_y(x,y)=\Re q(x+iy)>\frac13.
\]
Thus, for each $v\in\mathbb R$, there is a unique real number
$y_v(x)$ satisfying $V(x,y_v(x))=v$. These functions are real
analytic by the implicit function theorem. Differentiation along
the phase curve gives
\begin{equation}\label{eq:inverse-phase-growth}
 \frac{d}{dx}U(x+iy_v(x))
 =
 \frac{|q(x+iy_v(x))|^2}{\Re q(x+iy_v(x))}
 >\frac13.
\end{equation}
At its left endpoint, Euler's integral implies
\[
 U(3+iy_v(3))
 =\log\left|\frac{\Gamma(3+iy_v(3))}{3+iy_v(3)}\right|
 \le\log\frac{\Gamma(3)}3
 =\log(2/3)<0.
\]
On the other hand, \eqref{eq:inverse-phase-growth} shows that
$U(x+iy_v(x))\to\infty$ as $x\to\infty$.
It therefore assumes every positive real value. This proves
\eqref{eq:inverse-image-inclusion} for every imaginary coordinate
$v$.
\end{proof}

\subsection{Global inverse branches and quantitative estimates}
\label{subsec:inverse-global-branches}

Let
\[
 \mathscr L:\mathcal P\longrightarrow\mathcal R_3
\]
denote the restriction of the inverse of $L$ to the half-plane
$\mathcal P$ supplied by
Proposition~\ref{prop:inverse-logarithmic-range}.
For $a\in\mathbb C$ and $r>0$, write
$D(a,r)=\{\zeta:|\zeta-a|<r\}$.

\begin{proposition}\label{prop:inverse-gamma-branches}
Uniformly for $w\in\mathcal P$,
\begin{equation}\label{eq:inverse-logarithmic-derivatives}
 |\mathscr L'(w)|\le3,\qquad
 |\mathscr L''(w)|\le15.
\end{equation}
Let $a\ne0$ be real, let $0<r<|a|-1$, and let $j\in\mathbb Z$
satisfy
\[
 (-1)^j=\operatorname{sgn}a.
\]
On $D(a,r)$ define
\begin{equation}\label{eq:inverse-logarithmic-lift}
 \lambda_{a,j}(\zeta)
 =\log|a|+ij\pi+\operatorname{Log}(\zeta/a),
 \qquad
 Z_{a,j}(\zeta)=\mathscr L(\lambda_{a,j}(\zeta)),
\end{equation}
where the logarithm of $\zeta/a$ is normalized to vanish at
$\zeta=a$. Then $Z_{a,j}$ is holomorphic and injective, and
\begin{equation}\label{eq:inverse-gamma-identity}
 F(Z_{a,j}(\zeta))=\zeta.
\end{equation}
Its derivatives satisfy
\begin{equation}\label{eq:inverse-gamma-derivatives}
 |Z_{a,j}'(\zeta)|\le\frac3{|\zeta|},\qquad
 |Z_{a,j}''(\zeta)|\le\frac{18}{|\zeta|^2}.
\end{equation}
In particular,
\begin{equation}\label{eq:inverse-gamma-lipschitz}
 |Z_{a,j}(\zeta)-Z_{a,j}(\eta)|
 \le\frac{3|\zeta-\eta|}{|a|-r}
 \qquad(\zeta,\eta\in D(a,r)).
\end{equation}
Every preimage in $\mathcal R_3$ of a point of $D(a,r)$ belongs
to exactly one of these branches, with $j$ of the prescribed parity.
\end{proposition}

\begin{proof}
For $z=\mathscr L(w)$, differentiation of $L(\mathscr L(w))=w$
gives
\[
 \mathscr L'(w)=\frac1{q(z)},\qquad
 \mathscr L''(w)=-\frac{q'(z)}{q(z)^3}.
\]
Lemma~\ref{lem:inverse-digamma-bounds} proves
\eqref{eq:inverse-logarithmic-derivatives}.

The disk $\{\zeta/a:\zeta\in D(a,r)\}$ lies in the right
half-plane. Its normalized logarithm is therefore well defined.
Furthermore,
\[
 e^{\lambda_{a,j}(\zeta)}=\zeta,\qquad
 \Re\lambda_{a,j}(\zeta)=\log|\zeta|>0.
\]
Thus \eqref{eq:inverse-logarithmic-lift} is defined on the entire
disk, and \eqref{eq:inverse-gamma-identity} follows. The latter
identity also proves injectivity of $Z_{a,j}$.

Differentiating the composition gives
\[
 Z_{a,j}'(\zeta)
 =\frac{\mathscr L'(\lambda_{a,j}(\zeta))}{\zeta},
 \qquad
 Z_{a,j}''(\zeta)
 =\frac{\mathscr L''(\lambda_{a,j}(\zeta))
              -\mathscr L'(\lambda_{a,j}(\zeta))}{\zeta^2}.
\]
This proves \eqref{eq:inverse-gamma-derivatives}.
Integration along a line segment in the disk proves
\eqref{eq:inverse-gamma-lipschitz}.

Finally, suppose $z\in\mathcal R_3$ and $F(z)=\zeta\in D(a,r)$.
Since $\Re L(z)=\log|\zeta|>0$, the value $L(z)$ is one of the
logarithmic lifts $\lambda_{a,j}(\zeta)$ of the required parity.
It determines $j$ uniquely. Injectivity of $L$ then gives
$z=Z_{a,j}(\zeta)$.
\end{proof}

The estimates in this proposition are independent of the logarithmic
index. In particular, they describe all the relevant unperturbed
inverse branches; they do not assert that $F$ itself is globally
injective.

\subsection{Gamma phase and amplitude coordinates}
\label{subsec:inverse-phase-amplitude}

For real $x\ge3$ and $y\ge0$, put
\begin{equation}\label{eq:inverse-phase-amplitude}
 F_x=\frac{\Gamma(x)}x,\qquad
 R_x(y)=|F(x+iy)|,\qquad
 \Theta_x(y)=\Im L(x+iy).
\end{equation}
For an integer $N$, this gives the notation $F_N$, $R_N$ and
$\Theta_N$ used below.

\begin{lemma}\label{lem:inverse-phase-geometry}
For every $x\ge3$, the phase $\Theta_x(y)$ increases strictly from
zero to infinity. For each $j\ge1$ there is therefore a unique
$y_{x,j}>0$ such that
\begin{equation}\label{eq:inverse-phase-levels}
 \Theta_x(y_{x,j})=j\pi.
\end{equation}
Write $R_{x,j}=R_x(y_{x,j})$. The amplitude $R_x(y)$ decreases
strictly with $y>0$ and increases strictly with $x$.
Along a fixed positive phase,
\begin{align}
 \frac{d}{dx}y_{x,j}
 &=-\frac{\Im q(x+iy_{x,j})}{\Re q(x+iy_{x,j})}<0,
 \label{eq:inverse-phase-slope}\\
 \frac{d}{dx}\log R_{x,j}
 &=\frac{|q(x+iy_{x,j})|^2}{\Re q(x+iy_{x,j})}>0.
 \label{eq:inverse-amplitude-slope}
\end{align}
Moreover,
\begin{equation}\label{eq:inverse-phase-derivative-bounds}
 \log x-\frac2x
 <\Theta_x'(y)
 \le\log\sqrt{x^2+y^2}+\frac1x.
\end{equation}
\end{lemma}

\begin{proof}
The phase derivative is $\Theta_x'(y)=\Re q(x+iy)>1/3$,
and $\Theta_x(0)=0$. This proves existence and uniqueness of
\eqref{eq:inverse-phase-levels} and the derivative bounds.
The implicit function theorem makes $y_{x,j}$ real analytic.

Euler's Gamma product gives
\begin{equation}\label{eq:inverse-modulus-product}
 \log\frac{R_x(y)}{F_x}
 =
 -\frac12\log(1+y^2/x^2)
 -\frac12\sum_{n=0}^\infty
       \log\left(1+\frac{y^2}{(x+n)^2}\right).
\end{equation}
This proves strict decrease with $y>0$. Strict increase with
$x$ follows from
$\partial_x\log R_x(y)=\Re q(x+iy)>0$.

The Cauchy--Riemann equations give
$\partial_x\Theta_x(y)=\Im q(x+iy)$.
Implicit differentiation proves \eqref{eq:inverse-phase-slope}.
Writing $L=U+iV$ and using $U_y=-\Im q$, we obtain
\[
 \frac{d}{dx}U(x+iy_{x,j})
 =\Re q+\frac{(\Im q)^2}{\Re q}
 =\frac{|q|^2}{\Re q}.
\]
This is \eqref{eq:inverse-amplitude-slope}.
\end{proof}

\begin{lemma}\label{lem:inverse-amplitude-envelopes}
For real $x\ge3$,
\begin{align}
 \log\frac{R_x(y)}{F_x}
 &\ge-\frac{y^2}{2}
          \left(\frac1x+\frac2{x^2}\right)
 &&(y\ge0),
 \label{eq:inverse-amplitude-lower}\\
 \frac{R_x(y)}{F_x}
 &\le e^{-y^2/(4x)}
 &&(0\le y\le x),
 \label{eq:inverse-amplitude-gaussian-upper}\\
 \frac{R_x(y)}{F_x}
 &\le e^{-c_0y},
 \qquad c_0=\frac12\log(17/16)>0
 &&(y\ge x).
 \label{eq:inverse-amplitude-tail}
\end{align}
For all sufficiently large integers $N$,
\begin{equation}\label{eq:inverse-amplitude-cap}
 R_{N+1}(N^2-1)<1,
\end{equation}
and
\begin{equation}\label{eq:inverse-zero-height-cap}
 G(z)\ne0
 \quad\text{if}\quad
 3\le\Re z\le N,\quad \Im z\ge N^2.
\end{equation}
\end{lemma}

\begin{proof}
Integral comparison gives
\[
 \frac1x\le\sum_{n=0}^\infty(x+n)^{-2}
 \le\frac1x+\frac1{x^2}.
\]
Applying $\log(1+t)\le t$ to
\eqref{eq:inverse-modulus-product} proves
\eqref{eq:inverse-amplitude-lower}.
When $y\le x$, every quotient $y^2/(x+n)^2$ is at most one.
The inequality $\log(1+t)\ge t/2$ on $[0,1]$ then gives
\eqref{eq:inverse-amplitude-gaussian-upper}.

When $y\ge x$, retain only the factors for which
$y\le x+n\le4y$. There are at least $y$ such factors, and each
logarithm is at least $\log(17/16)$. This proves
\eqref{eq:inverse-amplitude-tail}.

The elementary factorial bound $F_{N+1}\le(N+1)^{N+1}$ gives
\[
 R_{N+1}(N^2-1)
 \le (N+1)^{N+1}e^{-c_0(N^2-1)}\longrightarrow0.
\]
Thus \eqref{eq:inverse-amplitude-cap} holds eventually.
For $3\le x\le N$ and $y\ge N^2$, monotonicity gives
\[
 |W(x+iy)|
 \le R_N(y)+\frac1{|x+iy|}
 <1+\frac13=\frac43<y.
\]
The sine-modulus comparison from Section~\ref{sec:phase-straightening} excludes a zero of $G$.
\end{proof}

The phase levels have a direct inverse-function interpretation.
For a signed half-integer $a$ with $|a|>1$ and
$(-1)^j=\operatorname{sgn}a$, the point
\begin{equation}\label{eq:inverse-gamma-centre}
 z_{a,j}:=\mathscr L(\log|a|+ij\pi)
\end{equation}
lies on the phase curve $\Theta_x(y)=j\pi$ and has amplitude $|a|$.
Its position relative to a vertical boundary is therefore determined
by the increasing function $x\mapsto R_{x,j}$.

\begin{lemma}\label{lem:inverse-dominant-estimates}
Fix $M>0$. Uniformly for
\[
 N-2\le x\le N+2,\qquad |y|\le M\sqrt N+2,
\]
as $N\to\infty$,
\begin{align}
 \Re q(x+iy)&=\log N+O_M(N^{-1}),
 \label{eq:inverse-dominant-real}\\
 |\Im q(x+iy)|&\le C_M|y|/N,
 \qquad |q'(x+iy)|\le C/N.
 \label{eq:inverse-dominant-imaginary}
\end{align}
Consequently the number of phase levels with
$0<y_{N,j}\le M\sqrt N$ is $O_M(\sqrt N\log N)$.
Also,
\begin{equation}\label{eq:inverse-dominant-amplitude}
 |F(x+iy)|\ge c_M F_N/N
 \quad
 (N-1\le x\le N,\ 0\le y\le M\sqrt N).
\end{equation}

Uniformly for $|x-N|\le1$ and phase levels with $y_{N,j}\le N^2$,
one has, for all sufficiently large $N$,
\begin{align}
 |y_{x,j}-y_{N,j}|
 &\le \frac{4|x-N|}{\log N},
 \label{eq:inverse-phase-boundary-stability}\\
 \left|\log\frac{R_{x,j}}{R_{N,j}}\right|
 &\le40|x-N|\log N.
 \label{eq:inverse-amplitude-boundary-stability}
\end{align}
\end{lemma}

\begin{proof}
The lower and upper bounds for $\Re q$ in
Lemma~\ref{lem:inverse-digamma-bounds} differ from $\log N$ by
$O_M(N^{-1})$ on the stated region. The imaginary-part estimate follows
from
\[
 |\Im q(x+iy)|
 \le\arctan(|y|/x)+\frac{2|y|}{x^2+y^2}
 \le\frac{|y|}{x}+\frac{2|y|}{x^2}.
\]
The bound for $q'$ follows from
\eqref{eq:inverse-second-derivative}.
Integration of $\Theta_N'=\Re q$ bounds the number of phase levels.

On the real interval $[N-1,N]$,
$q(t)<\log t\le\log N$, and hence
\[
 F_x\ge F_NN^{x-N}\ge F_N/N.
\]
Combining this with
\eqref{eq:inverse-amplitude-lower} proves
\eqref{eq:inverse-dominant-amplitude}.

For the final assertions, throughout $N-1\le x\le N+1$ the lower bound
for $\Re q$ is at least $\tfrac12\log N$ eventually, while
$|\Im q|<2$. Formula \eqref{eq:inverse-phase-slope} therefore gives
\eqref{eq:inverse-phase-boundary-stability}, without a height restriction.
If $y_{N,j}\le N^2$, the relevant phase curve consequently stays below
$N^2+1$ on this interval. The upper bound for $\Re q$ and
$|\Im q|<2$ then imply
\[
 \frac{|q|^2}{\Re q}\le40\log N
\]
there for sufficiently large $N$. Integrating
\eqref{eq:inverse-amplitude-slope} proves
\eqref{eq:inverse-amplitude-boundary-stability}.
\end{proof}

These estimates are uniform over the phase indices in the growing
height windows. They follow from convergent products and series;
no complex Stirling expansion is required here.

\subsection{Uniform large-target matching}
\label{subsec:inverse-large-target-matching}

Write the exact equation \eqref{eq:phase-gamma-targets} as
\begin{equation}\label{eq:inverse-perturbed-target}
 F(z)+E_s(z)=a,\qquad
 E_s(z)=\frac1z-s\mathscr A(z),\qquad
 a=-s\bigl(k+\tfrac12\bigr).
\end{equation}
For an integer $N$, fix the scales
\begin{equation}\label{eq:inverse-matching-scales}
 T_N=N^{10},\qquad B_N=4N^2,\qquad
 \eta_N=100N^{-8},\qquad d_N=N^{-2}.
\end{equation}
In particular, $\eta_N<d_N$ eventually.

\begin{proposition}\label{prop:inverse-large-target-matching}
For all sufficiently large $N$, the following assertions hold
uniformly in the labels.

Let $a\in\mathbb Z+\tfrac12$, $|a|>T_N$, and let $j\ge1$ satisfy
$(-1)^j=\operatorname{sgn}a$. Suppose its Gamma inverse centre
\eqref{eq:inverse-gamma-centre} satisfies
\begin{equation}\label{eq:inverse-admissible-centre}
 4\le\Re z_{a,j}\le N+\tfrac12,\qquad
 \tfrac34\le\Im z_{a,j}\le N^2+\tfrac12.
\end{equation}
For each $s=\pm1$, put $k=-sa-\tfrac12\in\mathbb Z$.
There is exactly one solution of $\Phi_s(z)=k$, counted with
multiplicity, in
\[
 Z_{a,j}(D(a,2B_N)).
\]
It is a simple zero $z_{s,a,j}$ of $G$, and
\begin{equation}\label{eq:inverse-root-displacement}
 |z_{s,a,j}-z_{a,j}|
 \le\frac{3B_N}{|a|-2B_N}<\eta_N.
\end{equation}
Zeros obtained from distinct triples $(s,a,j)$ are distinct.

Conversely, every zero satisfying
\begin{equation}\label{eq:inverse-existing-large-zero}
 3\le\Re z\le N,\qquad \Im z\ge1,\qquad |a|>T_N,
\end{equation}
where $a$ is its target in
\eqref{eq:inverse-perturbed-target}, has exactly one such triple
and satisfies \eqref{eq:inverse-root-displacement}.
\end{proposition}

\begin{proof}
Since $|a|-2B_N>1$, Proposition~\ref{prop:inverse-gamma-branches}
defines the branch on a neighbourhood of the closed target disk.
For $|\zeta-a|\le2B_N$,
\begin{equation}\label{eq:inverse-disk-displacement}
 |Z_{a,j}(\zeta)-z_{a,j}|
 \le\frac{6B_N}{|a|-2B_N}<25N^{-8}.
\end{equation}
The admissibility conditions therefore place its image in
\[
 3<\Re z<N+1,\qquad \tfrac12<\Im z<N^2+1.
\]
Section~\ref{sec:phase-straightening} gives $|\mathscr A(z)-z|<1$ there. Consequently
\begin{equation}\label{eq:inverse-perturbation-bound}
 |E_s(z)|
 \le\frac13+|z|+1
 \le N^2+N+\frac{10}{3}<B_N.
\end{equation}
In particular, the composition $E_s\circ Z_{a,j}$ is holomorphic
near the closed disk.

On the circle $|\zeta-a|=2B_N$, the perturbation in
\[
 \zeta-a+E_s(Z_{a,j}(\zeta))
\]
has modulus less than $B_N$, whereas $|\zeta-a|=2B_N$.
Rouch\'e's theorem gives exactly one zero, counted with multiplicity.
The identity
\[
 F(z)+E_s(z)-a=-s(\Phi_s(z)-k)
\]
and conformality of $Z_{a,j}$ show that the corresponding integer
preimage is simple. Proposition~\ref{prop:phase-integer-preimages}
then makes it a simple zero of $G$.

At this root,
$|\zeta-a|=|E_s(Z_{a,j}(\zeta))|<B_N$.
The inverse-branch Lipschitz estimate proves
\eqref{eq:inverse-root-displacement}.

We next prove the converse. By
\eqref{eq:inverse-zero-height-cap}, a zero in
\eqref{eq:inverse-existing-large-zero} has $\Im z<N^2$.
The same elementary estimate as in
\eqref{eq:inverse-perturbation-bound} gives $|E_s(z)|<B_N$, so
\[
 |F(z)-a|<B_N.
\]
Such a zero has $\Re z>4$: on $3\le x\le4$, monotonicity gives
$|F(x+iy)|\le F_4=3/2$, incompatible with
$|F(z)|>|a|-B_N$.

There is a unique integer $j$ of the prescribed parity such that
\[
 L(z)=\log|a|+ij\pi+\operatorname{Log}(F(z)/a).
\]
The logarithmic error is bounded by
\[
 \bigl|\operatorname{Log}(F(z)/a)\bigr|
 \le\frac{B_N}{|a|-B_N}.
\]
On the other hand,
$\Im L(z)>\Im z/3\ge1/3$.
For large $N$, the error is less than $1/3$, so $j\ge1$.
Since $\Re L(z)=\log|F(z)|>0$, global injectivity gives
$z=Z_{a,j}(F(z))$.

The inverse estimate now gives
\[
 |z-z_{a,j}|
 \le\frac{3B_N}{|a|-2B_N}<13N^{-8}.
\]
Thus the centre lies in
\eqref{eq:inverse-admissible-centre}: its real part is at most
$N+\eta_N$, its imaginary part lies between $3/4$ and
$N^2+1/2$, and $|F(z_{a,j})|=|a|>T_N$ forces
$\Re z_{a,j}>4$. The construction already proved therefore
captures this zero.

Finally, for fixed $s$, distinct targets $a$ give distinct values
of the function $F+E_s$ and cannot produce the same root.
For fixed $s,a$, distinct $j$ give distinct logarithmic lifts of
the same value $F(z)$ and cannot coincide.
Opposite analytic signs cannot share a zero by
Proposition~\ref{prop:phase-integer-preimages}.
This proves both distinctness and uniqueness of the reverse
assignment.
\end{proof}

The matching neighbourhoods for different targets need not be
disjoint. The uniqueness assertion concerns a fixed triple
$(s,a,j)$; a matching neighbourhood may contain zeros with other
labels. The preceding proof supplies the distinctness needed
for counting without imposing disjointness of these neighbourhoods.

For fixed $M>0$, if the centre lies in
$N-1\le\Re z\le N$, $1\le\Im z\le M\sqrt N$, the displacement
estimate sharpens to
\begin{equation}\label{eq:inverse-dominant-displacement}
 |z_{s,a,j}-z_{a,j}|
 \le C_M\frac{N}{|a|\log N}.
\end{equation}
Indeed, the global estimate first keeps the inverse disk in a
slightly enlarged dominant window.
Lemma~\ref{lem:inverse-dominant-estimates} then gives
$|q|\asymp\log N$, so
$|Z_{a,j}'|\le C_M/(|a|\log N)$ there, while
$|E_s|\le C_MN$. Applying these bounds to
$|\zeta-a|=|E_s|$ proves
\eqref{eq:inverse-dominant-displacement}.

\subsection{Counting large targets and preparing the exhaustion}
\label{subsec:inverse-large-target-counting}

At a zero of height at least one, denote its uniquely assigned
target in \eqref{eq:inverse-perturbed-target} by $a(z)$.
Let $\mathcal M(N)$ count, with multiplicity, the zeros satisfying
\eqref{eq:inverse-existing-large-zero}.
For $r\ge0$, define
\begin{equation}\label{eq:inverse-target-count-function}
 C_N(r)=
 \left(\left\lfloor r+\tfrac12\right\rfloor-T_N\right)_+,
 \qquad t_+=\max(t,0).
\end{equation}
This is exactly the number of positive half-integers $b$ with
$T_N<b\le r$.

\begin{proposition}\label{prop:inverse-large-target-bracket}
Put
\begin{equation}\label{eq:inverse-first-counted-phase}
 j_0(N)=\left\lceil\frac{\Theta_N(2)}{\pi}\right\rceil+1.
\end{equation}
For all sufficiently large integers $N$,
\begin{equation}\label{eq:inverse-large-target-bracket}
 2\sum_{j\ge j_0(N)}C_N(R_{N-d_N,j})
 \le\mathcal M(N)
 \le2\sum_{j\ge1}C_N(R_{N+\eta_N,j}).
\end{equation}
Both sums have $O(N^2\log N)$ nonzero terms, and
$j_0(N)=O(\log N)$. All zeros counted by $\mathcal M(N)$ are
simple.
\end{proposition}

\begin{proof}
Every counted zero has a unique matching triple.
Its centre has real part at most $N+\eta_N$, so
\eqref{eq:inverse-amplitude-slope} gives
\[
 |a|=R_{\Re z_{a,j},j}\le R_{N+\eta_N,j}.
\]
For a fixed $j$, the sign of $a$ is prescribed by $(-1)^j$.
There are exactly $C_N(R_{N+\eta_N,j})$ available magnitudes
for each analytic sign $s$. Injectivity of the matching proves
the upper bound.

Conversely, let $j\ge j_0(N)$ and choose a signed half-integer
$a$ with
\[
 (-1)^j=\operatorname{sgn}a,\qquad
 T_N<|a|\le R_{N-d_N,j}.
\]
Its centre exists by the global inverse construction.
Monotonicity along the phase curve gives
$\Re z_{a,j}\le N-d_N$, while $|a|>T_N$ gives
$\Re z_{a,j}>4$.
Since $\partial_x\Theta_x(2)>0$,
\[
 \Theta_{\Re z_{a,j}}(2)
 \le\Theta_N(2)<j\pi,
\]
and hence $\Im z_{a,j}>2$.
The amplitude cap
\eqref{eq:inverse-amplitude-cap}, together with monotonicity in
$x$ and $y$, gives $\Im z_{a,j}<N^2-1$.
Thus the matching proposition applies. Its root has
$3<\Re z<N$ and $\Im z>1$, because
$\eta_N<d_N$. Both analytic signs give distinct simple zeros.
This proves the lower bound.

Any nonzero summand requires $R_{x,j}>T_N$ for
$x=N-d_N$ or $N+\eta_N$. The amplitude cap then forces
$y_{x,j}<N^2$. Therefore
\[
 j\pi<\Theta_{N+1}(N^2)=O(N^2\log N),
\]
by \eqref{eq:inverse-phase-derivative-bounds}.
This proves the finite support assertion. The same derivative
bound on $0\le y\le2$ gives $j_0(N)=O(\log N)$.
Simplicity follows from the matching proposition.
\end{proof}

The finite bracket keeps integer rounding explicit.
In particular,
$C_N(r)=(r-T_N)_++O(1)$ on the nontrivial levels, so the
rounding loss involves only $O(N^2\log N)$ levels.
No phase-sum asymptotic has been used.

A more precise statement is available in each fixed dominant
height window.

\begin{proposition}\label{prop:inverse-dominant-window-count}
Fix $M>0$ and put
\[
 U_{N,M}=\{z:N-1<\Re z<N,\ 1<\Im z<M\sqrt N\}.
\]
Then, as $N\to\infty$ through the integers,
\begin{equation}\label{eq:inverse-dominant-window-count}
 N_G(U_{N,M})
 =
 2\sum_{\substack{j\ge1\\1<y_{N,j}<M\sqrt N}}R_{N,j}
 +O_M(F_N).
\end{equation}
Every zero in this window is simple for sufficiently large $N$.
Changing any of the four sides from open to closed leaves the
same estimate valid.
\end{proposition}

\begin{proof}
Write $Y=M\sqrt N$.
The estimates in
Lemma~\ref{lem:inverse-dominant-estimates} and
\eqref{eq:inverse-amplitude-lower} show that
\[
 |F(z)|\ge c_MF_N/N
\]
on the window and on its $\eta_N$-enlargement.
For the enlargement, integration on the real axis introduces
only a factor $N^{-\eta_N}$, which is bounded below.
The last $\lfloor N/2\rfloor$ factors of $(N-1)!$ show that
$F_N$ exceeds every fixed power of $N$.
Since $|E_s(z)|\le C_MN$ on this region, every exact zero there
has $|a(z)|>T_N$ eventually. Every exact zero in the original window, or on any
of its sides with height at least one, is therefore
covered by Proposition~\ref{prop:inverse-large-target-matching} and is simple.
The same amplitude lower bound holds throughout
the enlargement used below for the boundary-collar
comparison.

First count the unperturbed centres, namely the solutions of
$F(z)\in\mathbb Z+\tfrac12$ in $U_{N,M}$.
A phase curve $\Theta_x(y)=j\pi$ crosses both vertical sides
exactly when
\[
 \Theta_N(1)<j\pi<\Theta_{N-1}(Y),
\]
apart from possible endpoint equalities. On such a curve the
amplitude increases strictly with $x$. Its number of
half-integer preimages is consequently
\[
 R_{N,j}-R_{N-1,j}+O(1).
\]
The sign of the target is fixed by the parity of $j$.

The only other phase curves meeting the window are clipped by
its bottom or top. For $v=1,Y$,
\[
 \Theta_N(v)-\Theta_{N-1}(v)
 =\int_{N-1}^N\Im q(x+iv)\,dx
 =O_M(v/N).
\]
These intervals have length less than $\pi$ eventually, so only
$O_M(1)$ phase levels are clipped or meet horizontal endpoints.
Each contributes at most $O_M(F_N)$ targets.

The Gamma recurrence gives, for $y\ge0$,
\begin{equation}\label{eq:inverse-adjacent-amplitudes}
 \frac{R_{N-1}(y)}{R_N(y)}
 =
 \frac{|N+iy|}{|N-1+iy|^2}
 \le\frac{N}{(N-1)^2}\le\frac3N.
\end{equation}
Since $y_{N-1,j}>y_{N,j}$ and amplitude decreases with height,
\[
 R_{N-1,j}\le\frac3N R_{N,j}.
\]
There are $J=O_M(\sqrt N\log N)$ relevant phases, and
$R_{N,j}\le F_N$. Their total left-boundary contribution is
therefore $O_M(F_N\log N/\sqrt N)=O_M(F_N)$.
The integer rounding error $O(J)$ is smaller.
It follows that the number of unperturbed centres in the
window is
\begin{equation}\label{eq:inverse-unperturbed-window-count}
 \#\{z\in U_{N,M}:F(z)\in\mathbb Z+\tfrac12\}
 =
 \sum_{\substack{j\ge1\\1<y_{N,j}<Y}}R_{N,j}
 +O_M(F_N).
\end{equation}

It remains to control centres whose matches cross a boundary.
Use collars of thickness $\eta_N$ around the four sides,
including their corners.
All relevant centres and roots remain in the dominant
enlargement considered above.

For a vertical collar, the fixed-phase amplitude derivative is
$O_M(\log N)$ by
\eqref{eq:inverse-amplitude-slope}.
The amplitude interval available to any one phase has length at
most $C_M\eta_NF_N\log N$.
Counting half-integers and summing over the $J$ phases bounds
the number of centres in these collars by
\[
 O_M\bigl(J\eta_NF_N\log N+J\bigr)=O_M(F_N).
\]
For a horizontal collar about $v=1$ or $Y$, the total phase
variation across the collar is
\[
 O_M(v/N)+O_M(\eta_N\log N)<\pi
\]
eventually. It meets only $O_M(1)$ phase levels and hence
contains $O_M(F_N)$ centres.

Every centre away from the collars has exactly two matches,
one for each analytic sign, and membership in the window is
preserved. Conversely, every exact zero in the window has a
unique matched centre; a discrepancy in membership can occur
only in the collars. The matching is injective for each label,
and the two analytic signs never share a zero.
Thus the exact count is twice
\eqref{eq:inverse-unperturbed-window-count}, up to
$O_M(F_N)$. This proves
\eqref{eq:inverse-dominant-window-count}.
The same collar bounds include boundary centres and roots,
so any consistent open or closed side convention has the
same estimate.
\end{proof}

For the complete strip count, define the remaining populations
by
\begin{align}
 \mathcal E_{\mathrm{small}}(N)
 &=
 \sum_{\substack{G(z)=0\\3\le\Re z\le N,\ \Im z\ge1\\
                  |a(z)|\le T_N}}m_G(z),
 \label{eq:inverse-small-remainder}\\
 \mathcal E_{\mathrm{low}}(N)
 &=
 \sum_{\substack{G(z)=0\\3\le\Re z\le N,\ 0<\Im z<1}}
                  m_G(z).
 \label{eq:inverse-low-remainder}
\end{align}
Then the counting convention of Section~\ref{sec:phase-straightening} gives the exact
decomposition
\begin{equation}\label{eq:inverse-exhaustion-decomposition}
 \mathcal N_G^+(N)
 =
 \mathcal M(N)+\mathcal E_{\mathrm{small}}(N)
 +\mathcal E_{\mathrm{low}}(N)+\pi(N)-1.
\end{equation}
The low term includes both the region below $h_0$ and the
remaining part of the transition band below height one.
The large-target bounds include the original vertical
boundaries through the displaced amplitude boundaries in
\eqref{eq:inverse-large-target-bracket}.
Independent estimates for the two remainder populations are
required to pass from the matched divisor to the complete
divisor; these are the subject of Section~\ref{sec:exhaustion}.

\section{Exhaustion of the zero divisor}
\label{sec:exhaustion}

We estimate the two exceptional populations defined at the end of
Section~\ref{sec:global-inverse-geometry}. Throughout this section, zeros are counted with their
holomorphic multiplicities, all implied constants are absolute, and
asymptotic statements concern integers $N\to\infty$.

\subsection{Jensen's formula and counting estimates}

We use the following consequence of Jensen's formula; see, for
example, \cite{Conway}. The formulation includes zeros on either
of the two circles.

\begin{lemma}[Jensen bound]
\label{lem:exhaustion-jensen}
Suppose that $f$ is holomorphic on a neighbourhood of
$\overline{D(c,R)}$ and $f(c)\ne0$. For $0<r<R$, let
\[
 n_f(c,r)
 =
 \sum_{\substack{f(\zeta)=0\\|\zeta-c|\le r}}m_f(\zeta).
\]
Then
\begin{equation}
\label{eq:exhaustion-jensen}
 n_f(c,r)\log\frac Rr
 \le
 \log\max_{|\zeta-c|\le R}|f(\zeta)|
 -\log|f(c)|.
\end{equation}
\end{lemma}

\begin{proof}
Choose $u\in(r,R)$ such that $f$ has no zero
on $|\zeta-c|=u$. Jensen's formula gives
\[
\sum_{\substack{f(\zeta)=0\\|\zeta-c|<u}}
m_f(\zeta)\log\frac{u}{|\zeta-c|}
=
\frac{1}{2\pi}
\int_0^{2\pi}
\log|f(c+ue^{i\theta})|\,d\theta
-\log|f(c)|.
\]
Every zero in the closed disk $D(c,r)$ contributes
at least its multiplicity times $\log(u/r)$.
The integral is at most
$\log\max_{|\zeta-c|\le R}|f(\zeta)|$.
Letting $u\uparrow R$ through radii avoiding
zeros proves \eqref{eq:exhaustion-jensen}. This argument also permits
zeros on the outer circle.

\end{proof}

The applications below use disks whose closures avoid all Gamma
poles. For the low-height applications, we use the original
holomorphic functions $G$ and $f_\varepsilon$ rather than extending
the corrected coordinates below their domain.

\subsection{Polynomial bound for small high targets}

\begin{proposition}
\label{prop:exhaustion-small-targets}
The small-target population satisfies
\begin{equation}
\label{eq:exhaustion-small-targets}
 E_{\mathrm{small}}(N)=O(N^{22}\log N).
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~3.5, all the relevant zeros have height less than $N^2$
for sufficiently large $N$. Put
\[
 T=N^6,\qquad c=iT,\qquad
 r=T-\frac34,\qquad R=T-\frac12.
\]
The inner disk contains the closed rectangle
\[
 3\le\Re z\le N,\qquad 1\le\Im z\le N^2.
\]
Indeed, since $N^2<T$, every point of this rectangle satisfies
\[
 |z-iT|^2\le N^2+(T-1)^2,
\]
and
\begin{equation}
\label{eq:exhaustion-high-disk-margin}
 r^2-\bigl(N^2+(T-1)^2\bigr)
 =\frac T2-N^2-\frac7{16}>0
 \qquad(N\ge2).
\end{equation}
The closed outer disk lies in $\Im z\ge1/2>h_0$.

For $s=\pm1$ and $a\in\mathbb Z+\tfrac12$ with $|a|\le T_N$,
consider
\[
 J_{s,a}(z)=W(z)-s\mathscr A(z)-a.
\]
On the right half-plane this equals $F(z)+E_s(z)-a$.
The displayed expression defines its holomorphic continuation to
a neighbourhood of the outer disk: that disk avoids $0$ and all
Gamma poles and lies in $\mathbb H_{h_0}$. No continuation of the
chosen logarithm $L$ across the imaginary axis is required.

We first obtain a uniform maximum-modulus bound. Set $b=T+2$,
an integer. On $\overline{D(iT,R)}$,
\[
 \frac52\le\Re(z+b)\le2T+\frac32,
 \qquad
 |z+\ell|\ge\frac12\quad(0\le\ell<b).
\]
The Gamma recurrence and Euler's integral therefore give
\[
 |\Gamma(z)|
 =
 \frac{|\Gamma(z+b)|}
      {\prod_{\ell=0}^{b-1}|z+\ell|}
 \le
 2^{T+2}\Gamma(\Re z+b)
 \le
 2^{T+2}\Gamma(2T+2).
\]
The last inequality follows from the log-convex endpoint bound
on $[2,2T+2]$.

Also $|z|\ge1/2$ and $|z|<2T$. Lemma~2.4 gives
$|\mathscr A(z)-z|<1$ on this disk. Consequently,
\[
 \max_{\overline{D(iT,R)}}|J_{s,a}|
 \le
 2^{T+3}\Gamma(2T+2)+2T+3+N^{10}.
\]
Since $\Gamma(2T+2)=(2T+1)!$, the elementary factorial upper
bound yields, uniformly in $s$ and $a$,
\begin{equation}
\label{eq:exhaustion-high-maximum}
 \log\max_{\overline{D(iT,R)}}|J_{s,a}|
 =O(T\log T).
\end{equation}

The value at the centre is uniformly separated from zero.
The reflection and recurrence formulas give
\[
 |\Gamma(iT)|^2=\frac{\pi}{T\sinh(\pi T)}<1
 \qquad(T\ge1),
\]
so $|W(iT)|<2/T$. Since $a$ is real,
\[
 |J_{s,a}(iT)|
 \ge|\Im J_{s,a}(iT)|
 \ge T-\frac2T-|\delta(iT)|
 >T-\frac2T-1>\frac T2
\]
for the values of $T$ under consideration. Furthermore,
\begin{equation}
\label{eq:exhaustion-high-jensen-denominator}
 \log\frac Rr
 =
 \log\left(1+\frac{1/4}{T-3/4}\right)
 \ge\frac1{4(T-1/2)}
 \ge\frac1{4T}.
\end{equation}
Lemma~\ref{lem:exhaustion-jensen} therefore bounds the number
of zeros of $J_{s,a}$ in the closed inner disk by
$O(T^2\log T)$, uniformly in both labels.

For $k=-sa-\tfrac12$,
\[
 J_{s,a}=-s(\Phi_s-k).
\]
Proposition~2.3 identifies the corresponding Goodspeed zeros and
preserves their multiplicities. It also gives a unique assignment
of the analytic sign and integer label. There are exactly
$2N^{10}$ half-integers with $|a|\le N^{10}$ and two analytic
signs. Summing the uniform bound gives
\[
 E_{\mathrm{small}}(N)
 =O\bigl(N^{10}T^2\log T\bigr)
 =O(N^{22}\log N).
\]
The strict containment in
\eqref{eq:exhaustion-high-disk-margin} includes zeros on both
vertical boundaries and on the line $\Im z=1$.
\end{proof}

\subsection{Low heights with small Gamma modulus}

\begin{lemma}
\label{lem:exhaustion-low-small-modulus}
Put $X_N=(\log N)^2$. The zeros satisfying
\[
 3\le\Re z\le N,\qquad
 0<\Im z<1,\qquad |F(z)|\le T_N
\]
have total multiplicity
\begin{equation}
\label{eq:exhaustion-low-small-modulus}
 O\bigl(X_N\Gamma(5X_N)\bigr)=o(F_N).
\end{equation}
\end{lemma}

\begin{proof}
We take $N$ sufficiently large throughout. Let
$n=\lfloor X_N\rfloor$. The lower amplitude bound in Lemma~3.5
gives
\[
 R_n(1)
 \ge F_n\exp\left(-\frac1{2n}-\frac1{n^2}\right)
 \ge e^{-1/n}F_n.
\]
For every integer $m\ge4$, the last $\lfloor m/2\rfloor$
factors of $(m-1)!$ are at least $m/2$. Hence
\begin{equation}
\label{eq:exhaustion-factorial-lower}
 F_m\ge
 \frac1m\left(\frac m2\right)^{\lfloor m/2\rfloor}.
\end{equation}
Since $n\sim(\log N)^2$, these estimates imply
$R_n(1)>N^{10}$ eventually. By the amplitude monotonicities
of Lemma~3.4,
\[
 |F(x+iy)|\ge R_n(1)>N^{10}
 \qquad(x\ge X_N,\ 0<y<1).
\]
The zeros under consideration therefore satisfy
$3\le\Re z<X_N$.

On the positive real axis,
\[
 W'(x)=F_xq(x)-x^{-2}>1
\]
for all sufficiently large $x$. Indeed, Lemmas~3.1 and~3.4,
together with \eqref{eq:exhaustion-factorial-lower}, give
$q(x)>1/3$ and $F_x\to\infty$. Thus
\[
 W(2X_N+1)-W(2X_N)>1.
\]
The intermediate value theorem supplies a real point
\[
 c\in[2X_N,2X_N+1],
 \qquad W(c)\in\mathbb Z+\frac14.
\]
For either analytic sheet factor,
\begin{equation}
\label{eq:exhaustion-low-basepoint}
 |f_\varepsilon(c)|^2
 =
 \sin^2(\pi W(c))+\sin^2(\pi c)
 \ge\frac12.
\end{equation}

Apply Lemma~\ref{lem:exhaustion-jensen} to
$f_\varepsilon$, with
\[
 r=c-2,\qquad R=c-1.
\]
The closed outer disk lies in $\Re z\ge1$, so the factors
are holomorphic on a neighbourhood of that disk. The inner disk
contains
\[
 3\le\Re z\le X_N,\qquad |\Im z|\le1,
\]
because
\[
 |z-c|^2\le(c-3)^2+1<(c-2)^2,
\]
the difference being $2c-6>0$. The outer circle passes through
$z=1$; zeros there are allowed by
Lemma~\ref{lem:exhaustion-jensen}.

For $z$ in the outer disk,
\[
 1\le\Re z\le2c-1\le5X_N,\qquad |z|\ge1.
\]
Euler's integral and log-convexity give
\[
 |\Gamma(z)|
 \le\Gamma(\Re z)
 \le\max\{1,\Gamma(5X_N)\}
 =\Gamma(5X_N).
\]
Consequently,
\[
 |W(z)|\le\Gamma(5X_N)+1,
 \qquad |\Im z|\le c-1.
\]
Using $|\sin w|\le e^{|\Im w|}\le e^{|w|}$, we obtain
\[
 \log\max_{|z-c|\le R}|f_\varepsilon(z)|
 =O\bigl(\Gamma(5X_N)+c\bigr)
 =O\bigl(\Gamma(5X_N)\bigr).
\]
Moreover,
\[
 \log\frac Rr
 =
 \log\left(1+\frac1{c-2}\right)
 \ge\frac1{c-1}.
\]
Together with \eqref{eq:exhaustion-low-basepoint}, Jensen's
bound therefore gives
\[
 n_{f_\varepsilon}(c,r)
 =O\bigl(X_N\Gamma(5X_N)\bigr).
\]
Since $\pi^2G=f_+f_-$, the multiplicity of a zero of $G$
is the sum of its multiplicities in the two factors.
Their bounds thus prove the first estimate in
\eqref{eq:exhaustion-low-small-modulus}. Additional real or
lower-half-plane zeros inside the disks only enlarge this
upper bound.

Finally, let $K=\lceil5X_N\rceil$. The log-convex endpoint
bound gives
\[
 \Gamma(5X_N)\le\Gamma(K)\le K^K
\]
for large $N$. Hence
\[
 \log\bigl(X_N\Gamma(5X_N)\bigr)
 =O\bigl((\log N)^2\log\log N\bigr).
\]
In contrast, \eqref{eq:exhaustion-factorial-lower} gives
\[
 \log F_N
 \ge
 \left(\frac N2-1\right)\log\frac N2-\log N.
\]
Their comparison proves
$X_N\Gamma(5X_N)=o(F_N)$.
\end{proof}

\subsection{Low heights with large Gamma modulus}

\begin{lemma}
\label{lem:exhaustion-low-large-modulus}
The zeros satisfying
\[
 3\le\Re z\le N,\qquad
 0<\Im z<1,\qquad |F(z)|>T_N
\]
have total multiplicity $O(F_N\log N)$.
\end{lemma}

\begin{proof}
Let $z=x+iy$ be one of these zeros. The zero equation gives
\[
 |\sin(\pi W(z))|=|\sin(\pi z)|\le\cosh\pi.
\]
For any complex $v$,
\[
 \sinh(\pi|\Im v|)
 \le|\sin(\pi v)|
 \le\cosh(\pi|\Im v|).
\]
Since $\sinh(2\pi)>\cosh\pi$, it follows that
\[
 |\Im W(z)|<2,\qquad
 |\Im F(z)|\le|\Im W(z)|+|1/z|<3.
\]
Choose an integer $m$ nearest to $\Re F(z)$, choosing the
smaller integer in a tie. Then
\begin{equation}
\label{eq:exhaustion-integer-localization}
 |F(z)-m|<4,\qquad |m|>N^{10}-4.
\end{equation}
The amplitude monotonicities in Lemma~3.4 give the direct bound
\begin{equation}
\label{eq:exhaustion-integer-range}
 |m|
 \le|\Re F(z)|+\frac12
 \le|F(z)|+\frac12
 \le F_N+\frac12.
\end{equation}
Also $x>3$, since
$|F(3+iy)|\le\Gamma(3)/3=2/3$.

There is a unique integer $j$, of parity
$(-1)^j=\operatorname{sgn}m$, such that
\begin{equation}
\label{eq:exhaustion-low-logarithmic-lift}
 L(z)=\log|m|+ij\pi+\operatorname{Log}(F(z)/m).
\end{equation}
Here the logarithm is the normalized branch used in
Proposition~3.3. By \eqref{eq:exhaustion-integer-localization},
\[
 \bigl|\operatorname{Log}(F(z)/m)\bigr|
 \le\frac4{|m|-4}<1
\]
for large $N$. Since $\Im L(z)>0$, this implies $j\ge0$.
Furthermore, Lemmas~3.1 and~3.4 imply
\[
 \Im L(z)\le\Theta_N(1)
 \le\log(N+1)+\frac1N.
\]
Consequently,
\begin{equation}
\label{eq:exhaustion-low-lift-range}
 0\le j\pi\le\log(N+1)+2.
\end{equation}

Fix a pair $(m,j)$ assigned to at least one of the zeros under
consideration, and select one such zero $z_0$.
Proposition~3.3 supplies the holomorphic injective branch
$Z_{m,j}$ on $D(m,40)$, with
\[
 F(Z_{m,j}(\zeta))=\zeta,\qquad
 Z_{m,j}(F(z_0))=z_0.
\]
Its image lies in $\Re z>3$. Its Lipschitz estimate gives,
for $\zeta\in D(m,40)$,
\[
 |Z_{m,j}(\zeta)-z_0|
 \le
 \frac{3|\zeta-F(z_0)|}{|m|-40}
 <
 \frac{132}{N^{10}-44}
 <\frac1{10}
\]
for sufficiently large $N$. Thus
\begin{equation}
\label{eq:exhaustion-low-inverse-height}
 |\Im Z_{m,j}(\zeta)|<\frac{11}{10}
 \qquad(\zeta\in D(m,40)).
\end{equation}
This estimate is required only for occupied pairs $(m,j)$;
the selected zero provides its uniform reference point.

Define
\[
 H_{m,j}(\zeta)=G(Z_{m,j}(\zeta)).
\]
This function is holomorphic on $D(m,40)$. Apply
Lemma~\ref{lem:exhaustion-jensen} with centre
$c_m=m+8i$, inner radius $14$, and outer radius $20$.
The closed outer disk lies in $D(m,40)$, since $8+20<40$.
The inner disk contains $D(m,4)$, since $8+4<14$.

At the centre, put $v=Z_{m,j}(c_m)$. Then
\[
 W(v)=m+8i+\frac1v,\qquad
 \Im W(v)\ge8-\frac13>7.
\]
Using \eqref{eq:exhaustion-low-inverse-height} and the reverse
triangle inequality in the defining sum for $G$, we obtain
\begin{equation}
\label{eq:exhaustion-low-large-basepoint}
 |H_{m,j}(c_m)|
 \ge
 \frac{\sinh^2(7\pi)-\cosh^2(11\pi/10)}{\pi^2}>1.
\end{equation}
For completeness, the last inequality needs no numerical
approximation. The bounds $3<\pi<22/7$ and $e<3$ give
\[
 \sinh(7\pi)>\sinh21
 >21+\frac{21^3}{6}>1500,
 \qquad
 \cosh(11\pi/10)<e^4<81,
 \qquad \pi^2<10.
\]

On the closed outer disk,
\[
 |\Im\zeta|\le28,\qquad
 |\Im W(Z_{m,j}(\zeta))|
 \le28+\frac13<29.
\]
Therefore
\begin{equation}
\label{eq:exhaustion-low-large-maximum}
 |H_{m,j}(\zeta)|
 \le
 M_0:=
 \frac{\cosh^2(29\pi)+\cosh^2(11\pi/10)}{\pi^2}.
\end{equation}
This bound is independent of $N$, $m$ and $j$.
Jensen's inequality now bounds the number of zeros in the
closed inner disk, counted with multiplicity, by
\[
 \frac{\log M_0}{\log(20/14)}<608.
\]
Indeed,
\[
 \log M_0<58\pi<\frac{1276}{7},
 \qquad
 \log(10/7)\ge\frac3{10},
 \qquad
 \frac{1276}{7}\frac{10}{3}
 =\frac{12760}{21}<608.
\]

Every zero assigned to $(m,j)$ has its $F$-value in $D(m,4)$.
Proposition~3.3 and
\eqref{eq:exhaustion-low-logarithmic-lift} place it on this
same inverse branch. Since the branch is conformal, composition
with it preserves zero multiplicities. Each occupied pair
therefore accounts for at most $608$ of the required zeros,
with multiplicity.

By \eqref{eq:exhaustion-integer-range}, the number of possible
nonzero integer labels is at most $2F_N+1$.
By \eqref{eq:exhaustion-low-lift-range}, there are at most
\[
 1+\frac{\log(N+1)+2}{\pi}
\]
possible indices for each label. Thus the total population is
bounded by
\[
 608(2F_N+1)
 \left(1+\frac{\log(N+1)+2}{\pi}\right)
 =O(F_N\log N).
\]
\end{proof}

\subsection{Complete-divisor exhaustion}

The preceding estimates show that the large-target
inverse-branch construction exhausts the complete
positive-strip divisor up to an error smaller than
the leading term established in Section~\ref{sec:asymptotic-zero-distribution}.

\begin{theorem}[Exhaustion of the exceptional populations]
\label{thm:exhaustion-complete-divisor}
As $N\to\infty$ through the positive integers,
\begin{align}
 E_{\mathrm{small}}(N)
   &=O(N^{22}\log N), \label{eq:exhaustion-small-summary}\\
 E_{\mathrm{low}}(N)
   &=O(F_N\log N). \label{eq:exhaustion-low-summary}
\end{align}
In particular,
\begin{equation}
\label{eq:exhaustion-exceptional-total}
 E_{\mathrm{small}}(N)+E_{\mathrm{low}}(N)
 =O(F_N\log N),
\end{equation}
and
\begin{equation}
\label{eq:exhaustion-complete-count}
 \mathcal N_G^+(N)=M(N)+O(F_N\log N).
\end{equation}
All zeros counted by $M(N)$ are simple for sufficiently large
$N$. No simplicity assertion is made for the exceptional
populations.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:exhaustion-small-targets} proves
\eqref{eq:exhaustion-small-summary}.
The two disjoint cases $|F(z)|\le T_N$ and $|F(z)|>T_N$
partition the low-height population.
Lemmas~\ref{lem:exhaustion-low-small-modulus}
and~\ref{lem:exhaustion-low-large-modulus} therefore give
\[
 E_{\mathrm{low}}(N)
 =
 O\bigl(X_N\Gamma(5X_N)\bigr)+O(F_N\log N)
 =
 O(F_N\log N).
\]
The factorial lower bound
\eqref{eq:exhaustion-factorial-lower} also implies
$N^{22}\log N=o(F_N)$, proving
\eqref{eq:exhaustion-exceptional-total}.

The exact decomposition at the end of Section~\ref{sec:global-inverse-geometry} is
\[
 \mathcal N_G^+(N)
 =
 M(N)+E_{\mathrm{small}}(N)+E_{\mathrm{low}}(N)
       +\pi(N)-1.
\]
Since $0\le\pi(N)-1\le N$, the real-prime contribution is
absorbed by the same error bound. This proves
\eqref{eq:exhaustion-complete-count}.
The simplicity assertion follows from Proposition~3.7.
\end{proof}

The estimates include zeros on either vertical boundary.
Height one belongs to the high-target partition, while all
strictly positive heights below one belong to
$E_{\mathrm{low}}(N)$. The arguments use no original Type
assignment and retain arbitrary multiplicities in both
exceptional populations.

The exhaustion theorem reduces the complete counting problem
to the matched population with an error $O(F_N\log N)$.
Section~\ref{sec:asymptotic-zero-distribution} will combine this result with the large-target
brackets and the Gamma phase-amplitude sums to obtain the
asymptotic count and the limiting height distribution.

\section{Asymptotic zero distribution}
\label{sec:asymptotic-zero-distribution}

We now evaluate the Gamma phase-amplitude sums and transfer
their asymptotics to the complete zero divisor. Unless a
dependence is indicated explicitly, all implied constants
are absolute.

\subsection{Quantitative phase summation}

For real $x\ge3$, define
\begin{equation}
\label{eq:distribution-phase-sum-definition}
 \Sigma(x)=\sum_{j\ge1}R_{x,j}.
\end{equation}
We first establish convergence and a uniform comparison with
the corresponding phase integral.

\begin{lemma}[Phase summation and tails]
\label{lem:distribution-phase-integral}
For every $x\ge3$, the series $\Sigma(x)$ converges.
For every $Y\ge0$,
\begin{equation}
\label{eq:distribution-truncated-integral-test}
 0\le
 \frac1\pi\int_0^Y R_x(y)\Theta_x'(y)\,dy
 -
 \sum_{\substack{j\ge1\\y_{x,j}\le Y}}R_{x,j}
 \le F_x.
\end{equation}
The same inequalities hold with $Y=\infty$. In particular,
\begin{equation}
\label{eq:distribution-phase-integral}
 \Sigma(x)
 =
 \frac1\pi\int_0^\infty R_x(y)\Theta_x'(y)\,dy
 +O(F_x).
\end{equation}
Moreover, uniformly for $x\ge3$ and $Y\ge x$,
\begin{equation}
\label{eq:distribution-phase-tail}
 \sum_{\substack{j\ge1\\y_{x,j}\ge Y}}R_{x,j}
 \le C F_x(1+\log Y)e^{-c_0Y},
\end{equation}
where $c_0>0$ is the constant in Lemma~3.5.
\end{lemma}

\begin{proof}
Fix $x$. By Lemma~3.4, $\Theta_x$ increases continuously from
zero to infinity, while $R_x$ decreases to zero. Define
\[
 g(u)=R_x\bigl(\Theta_x^{-1}(\pi u)\bigr),
 \qquad u\ge0,
\]
where the inverse is the real inverse of the phase function.
Then $g$ is decreasing, $g(0)=F_x$, and $g(j)=R_{x,j}$.

The phase integral is finite. Its restriction to $[0,x]$ is
finite by continuity. For $y\ge x$, Lemmas~3.1 and~3.5 give
\[
 R_x(y)\Theta_x'(y)
 \le
 F_xe^{-c_0y}\bigl(\log(2y)+1\bigr),
\]
which is integrable.

Put $V=\Theta_x(Y)/\pi$ and $m=\lfloor V\rfloor$.
Monotonicity gives
\[
 \sum_{j=1}^{m}g(j)\le\int_0^V g(u)\,du.
\]
For $m\ge1$, the difference on the right satisfies
\[
 \int_0^Vg(u)\,du-\sum_{j=1}^{m}g(j)
 \le
 g(0)-g(m)+(V-m)g(m)
 \le g(0).
\]
For $m=0$, the same bound follows from $V<1$.
Changing variables $u=\Theta_x(y)/\pi$ proves
\eqref{eq:distribution-truncated-integral-test}, including
the case in which $Y$ is itself a phase level.
Letting $Y\to\infty$ proves convergence and
\eqref{eq:distribution-phase-integral}.
The omitted level $j=0$ is accounted for by the error bound
$g(0)=F_x$.

For the tail, retain its first summand separately and apply
the same monotone comparison to the rest:
\[
 \sum_{y_{x,j}\ge Y}R_{x,j}
 \le
 R_x(Y)+\frac1\pi
 \int_Y^\infty R_x(y)\Theta_x'(y)\,dy.
\]
For $Y\ge x$, use the preceding exponential bound and
\[
 \int_Y^\infty e^{-c_0y}\log(2y)\,dy
 \le
 \frac{e^{-c_0Y}}{c_0}
 \left(\log(2Y)+\frac1{c_0Y}\right),
\]
obtained by integration by parts. Together with
$\int_Y^\infty e^{-c_0y}\,dy=e^{-c_0Y}/c_0$, this proves
\eqref{eq:distribution-phase-tail}.
\end{proof}

\begin{lemma}[Quantitative Gaussian approximation]
\label{lem:distribution-gaussian-approximation}
Uniformly for sufficiently large real $x$ and
$0\le t\le x^{1/8}$,
\begin{align}
 \log\frac{R_x(t\sqrt x)}{F_x}
 &=-\frac{t^2}{2}
   +O\left(\frac{t^2+t^4}{x}\right),
 \label{eq:distribution-log-gaussian}\\
 \left|
 \frac{R_x(t\sqrt x)}{F_x}-e^{-t^2/2}
 \right|
 &\le
 \frac{C}{x}e^{-t^2/2}(t^2+t^4),
 \label{eq:distribution-gaussian-error}\\
 \left|\Theta_x'(t\sqrt x)-\log x\right|
 &\le\frac{2+t^2/2}{x}.
 \label{eq:distribution-phase-density}
\end{align}
In particular,
\[
 \frac{R_x(t\sqrt x)}{F_x}\longrightarrow e^{-t^2/2}
\]
uniformly on every compact interval of $t\ge0$.
\end{lemma}

\begin{proof}
Integral comparison gives
\[
 \frac1x
 \le\sum_{n=0}^{\infty}(x+n)^{-2}
 \le\frac1x+\frac1{x^2},
 \qquad
 \sum_{n=0}^{\infty}(x+n)^{-4}
 \le\frac1{3x^3}+\frac1{x^4}.
\]
For $u\ge0$,
\[
 0\le u-\log(1+u)\le\frac{u^2}{2}.
\]
Apply this inequality to the exact logarithmic product in
Lemma~3.4, with $y=t\sqrt x$. It yields
\[
 \log\frac{R_x(t\sqrt x)}{F_x}
 =
 -\frac{xt^2}{2}
 \left(\frac1{x^2}
       +\sum_{n=0}^{\infty}(x+n)^{-2}\right)
 +\mathcal E_x(t),
\]
where
\[
 0\le\mathcal E_x(t)
 \le
 \frac{x^2t^4}{4}
 \left(\frac1{x^4}
       +\sum_{n=0}^{\infty}(x+n)^{-4}\right).
\]
Consequently, for $x\ge3$,
\[
 \left|
 \log\frac{R_x(t\sqrt x)}{F_x}+\frac{t^2}{2}
 \right|
 \le
 \frac{t^2}{x}
 +\frac{t^4}{4}
       \left(\frac1{3x}+\frac2{x^2}\right)
 \le\frac{t^2+t^4}{x}.
\]
This proves \eqref{eq:distribution-log-gaussian}.

On $0\le t\le x^{1/8}$, the last bound is at most
$2x^{-1/2}$. The inequality
$|e^v-1|\le e^{|v|}|v|$ therefore proves
\eqref{eq:distribution-gaussian-error}.

Finally, the phase-derivative bounds in Lemma~3.1 give
\[
 -\frac2x
 <
 \Theta_x'(t\sqrt x)-\log x
 \le
 \frac12\log\left(1+\frac{t^2}{x}\right)+\frac1x
 \le\frac{1+t^2/2}{x}.
\]
This implies \eqref{eq:distribution-phase-density}.
\end{proof}

\begin{proposition}[Quantitative phase sum]
\label{prop:distribution-phase-sum}
As $x\to\infty$ through real values,
\begin{equation}
\label{eq:distribution-phase-sum}
 \Sigma(x)
 =
 F_x\sqrt{\frac{x}{2\pi}}\log x+O(F_x).
\end{equation}
For each fixed $M>0$,
\begin{equation}
\label{eq:distribution-truncated-phase-sum}
 \sum_{\substack{j\ge1\\y_{x,j}\le M\sqrt x}}R_{x,j}
 =
 \frac{F_x\sqrt x\log x}{\pi}
       \int_0^M e^{-t^2/2}\,dt
 +O_M(F_x).
\end{equation}
\end{proposition}

\begin{proof}
Write
\[
 r_x(t)=\frac{R_x(t\sqrt x)}{F_x},
 \qquad T=x^{1/8}.
\]
Lemma~\ref{lem:distribution-gaussian-approximation} gives,
on $0\le t\le T$,
\[
 \left|
 r_x(t)\Theta_x'(t\sqrt x)-e^{-t^2/2}\log x
 \right|
 \le
 \frac{C}{x}e^{-t^2/2}
 \left\{\log x(t^2+t^4)+1+t^2\right\}.
\]
All the Gaussian moments on the right are finite. Hence
\begin{equation}
\label{eq:distribution-central-integral-error}
 \int_0^T
 \left|
 r_x(t)\Theta_x'(t\sqrt x)-e^{-t^2/2}\log x
 \right|\,dt
 =
 O\left(\frac{\log x}{x}\right).
\end{equation}

For $T\le t\le\sqrt x$, Lemma~3.5 gives
$r_x(t)\le e^{-t^2/4}$, and the phase-derivative bound gives
$\Theta_x'(t\sqrt x)\le C\log x$. Thus
\[
 \int_T^{\sqrt x}
 r_x(t)\Theta_x'(t\sqrt x)\,dt
 \le
 C\log x\int_T^\infty e^{-t^2/4}\,dt
 \le
 \frac{2C\log x}{T}e^{-T^2/4}
 =
 o\left(\frac{\log x}{x}\right).
\]
For the remaining range, changing back to $y=t\sqrt x$
and using the exponential estimate from the proof of
Lemma~\ref{lem:distribution-phase-integral} gives
\[
 \int_{\sqrt x}^{\infty}
 r_x(t)\Theta_x'(t\sqrt x)\,dt
 \le
 \frac{C(1+\log x)}{\sqrt x}e^{-c_0x}
 =
 o\left(\frac{\log x}{x}\right).
\]
Also,
\[
 \int_T^\infty e^{-t^2/2}\,dt
 \le T^{-1}e^{-T^2/2}.
\]
Combining these estimates with
\eqref{eq:distribution-central-integral-error}, we obtain
\begin{equation}
\label{eq:distribution-evaluated-phase-integral}
 \int_0^\infty R_x(y)\Theta_x'(y)\,dy
 =
 F_x\sqrt x\log x
       \int_0^\infty e^{-t^2/2}\,dt
 +O\left(\frac{F_x\log x}{\sqrt x}\right).
\end{equation}

Tonelli's theorem and polar coordinates give
\[
 \left(\int_0^\infty e^{-t^2/2}\,dt\right)^2
 =
 \int_0^{\pi/2}\int_0^\infty
       e^{-r^2/2}r\,dr\,d\theta
 =\frac{\pi}{2}.
\]
The integral is positive, so its value is $\sqrt{\pi/2}$.
Applying \eqref{eq:distribution-phase-integral} to
\eqref{eq:distribution-evaluated-phase-integral} now gives
\[
 \Sigma(x)
 =
 \frac{F_x\sqrt x\log x}{\pi}\sqrt{\frac\pi2}
 +O\left(F_x+\frac{F_x\log x}{\sqrt x}\right).
\]
Since $\log x/\sqrt x$ is bounded, this proves
\eqref{eq:distribution-phase-sum}.

For fixed $M$, the central estimates apply throughout
$[0,M]$ for sufficiently large $x$. They give
\[
 \int_0^{M\sqrt x}R_x(y)\Theta_x'(y)\,dy
 =
 F_x\sqrt x\log x\int_0^M e^{-t^2/2}\,dt
 +O_M\left(\frac{F_x\log x}{\sqrt x}\right).
\]
Equation \eqref{eq:distribution-truncated-integral-test}
proves \eqref{eq:distribution-truncated-phase-sum}.
Its error includes the lower endpoint and any phase level
exactly on the upper-height boundary.
\end{proof}

\subsection{Stability under boundary shifts}

\begin{lemma}[Boundary stability]
\label{lem:distribution-phase-stability}
Uniformly for $|h|\le N^{-2}$,
\begin{equation}
\label{eq:distribution-phase-stability}
 \Sigma(N+h)-\Sigma(N)
 =
 O\left(\frac{F_N(\log N)^2}{N^{3/2}}\right)
 =o(F_N).
\end{equation}
\end{lemma}

\begin{proof}
On the positive real axis, Lemma~3.1 gives
$0<q(x)<\log x$. Thus, uniformly for $|x-N|\le N^{-2}$,
\[
 \left|\log\frac{F_x}{F_N}\right|
 \le |x-N|\log(N+1),
\]
and in particular $F_x\asymp F_N$.

Taking $Y=N^2-1$ in
\eqref{eq:distribution-phase-tail} shows that, for some
absolute $c>0$,
\begin{equation}
\label{eq:distribution-high-phase-tail}
 \sum_{\substack{j\ge1\\y_{x,j}\ge N^2-1}}R_{x,j}
 =
 O(F_Ne^{-cN^2})
 \qquad(|x-N|\le N^{-2}).
\end{equation}
Indeed, $Y\ge x$ eventually, and the logarithmic factor in
that tail estimate is absorbed by the exponential.

For every phase index, without a height restriction,
Lemmas~3.1 and~3.4 give
\[
 \left|\frac{d}{dx}y_{x,j}\right|
 =
 \frac{|\Im q(x+iy_{x,j})|}
      {\Re q(x+iy_{x,j})}
 \le\frac4{\log N}
 \qquad(|x-N|\le1)
\]
for sufficiently large $N$. Consequently, if $y_{N,j}>N^2$
and $|h|\le N^{-2}$, then $y_{N+h,j}>N^2-1$.
Equation \eqref{eq:distribution-high-phase-tail} bounds the
sum over all these indices at both endpoints.

For the remaining indices, $y_{N,j}\le N^2$, Lemma~3.6 gives
\[
 \left|\log\frac{R_{N+h,j}}{R_{N,j}}\right|
 \le40|h|\log N.
\]
Since $|h|\log N\to0$ uniformly in the stated range,
\[
 \sum_{y_{N,j}\le N^2}
       |R_{N+h,j}-R_{N,j}|
 \le C|h|\log N\,\Sigma(N).
\]
Combining the two index classes yields
\[
 |\Sigma(N+h)-\Sigma(N)|
 \le C|h|\log N\,\Sigma(N)+CF_Ne^{-cN^2}.
\]
By Proposition~\ref{prop:distribution-phase-sum},
$\Sigma(N)=O(F_N\sqrt N\log N)$. Taking
$|h|\le N^{-2}$ proves
\eqref{eq:distribution-phase-stability}.
\end{proof}

\subsection{The complete zero-counting asymptotic}

\begin{proposition}[Matching with the phase-amplitude sum]
\label{prop:distribution-complete-matching}
As $N\to\infty$ through the positive integers,
\begin{equation}
\label{eq:distribution-matched-population}
 M(N)=2\Sigma(N)+O(F_N\log N),
\end{equation}
and
\begin{equation}
\label{eq:distribution-complete-matching}
 \mathcal N_G^+(N)=2\Sigma(N)+O(F_N\log N).
\end{equation}
\end{proposition}

\begin{proof}
For every $r\ge0$, the definition of $C_N$ gives
\begin{equation}
\label{eq:distribution-threshold-rounding}
 0\le r-C_N(r)\le T_N+\frac12.
\end{equation}
If $C_N(r)=0$, then $r<T_N+\tfrac12$.
Otherwise,
\[
 r-C_N(r)=T_N+r-\left\lfloor r+\frac12\right\rfloor
 \in[T_N-\tfrac12,T_N+\tfrac12).
\]
This proves \eqref{eq:distribution-threshold-rounding}.

Let $x=N-d_N$ or $x=N+\eta_N$. The number of phase levels
with $y_{x,j}\le N^2$ is
\[
 \left\lfloor\frac{\Theta_x(N^2)}{\pi}\right\rfloor
 =O(N^2\log N),
\]
by the phase-derivative bound in Lemma~3.4.
Summing \eqref{eq:distribution-threshold-rounding} over
these levels therefore costs $O(N^{12}\log N)$.

For all remaining levels, the amplitude cap in Lemma~3.5
gives $R_{x,j}<1$, so $C_N(R_{x,j})=0$. Their full amplitude
sum is $O(F_Ne^{-cN^2})$ by
\eqref{eq:distribution-high-phase-tail}. It follows that
\begin{equation}
\label{eq:distribution-rounded-sum}
 \sum_{j\ge1}C_N(R_{x,j})
 =
 \Sigma(x)+O(N^{12}\log N)+O(F_Ne^{-cN^2}).
\end{equation}
This argument separates the infinite tail before summing
the per-level threshold and rounding losses.

Moreover, $j_0(N)=O(\log N)$ and $R_{x,j}\le F_x$.
Discarding the indices $j<j_0(N)$ therefore costs at most
$O(F_N\log N)$, since $F_x\asymp F_N$.
Proposition~3.8 and \eqref{eq:distribution-rounded-sum}
now give
\[
 2\Sigma(N-d_N)-O(F_N\log N)-O(N^{12}\log N)
 \le M(N)
 \le2\Sigma(N+\eta_N).
\]
For sufficiently large $N$, both shifts have absolute value
at most $N^{-2}$. Lemma~\ref{lem:distribution-phase-stability}
replaces their phase sums by $\Sigma(N)+o(F_N)$.
The factorial lower bound
\eqref{eq:exhaustion-factorial-lower} gives
$N^{12}\log N=o(F_N)$. This proves
\eqref{eq:distribution-matched-population}.

The exhaustion formula
\eqref{eq:exhaustion-complete-count} proves
\eqref{eq:distribution-complete-matching}.
It includes the small-target population, the low-height
population and the prescribed real-prime contribution.
The displaced boundaries in Proposition~3.8 already
account for zeros on both original vertical boundaries.
\end{proof}

The factor two in these formulas comes from the two analytic
labels $s=\pm1$. All the matched zeros under consideration
already lie in the upper half-plane.

\begin{theorem}[Complete zero-counting asymptotic]
\label{thm:distribution-complete-count}
As $N\to\infty$ through the positive integers,
\begin{equation}
\label{eq:distribution-main-asymptotic}
 \mathcal N_G^+(N)
 =
 \sqrt{\frac2\pi}\,
 \frac{\Gamma(N)}{\sqrt N}\log N
 +
 O\left(\frac{\Gamma(N)}N\log N\right).
\end{equation}
Equivalently,
\begin{equation}
\label{eq:distribution-relative-error}
 \frac{\mathcal N_G^+(N)}
 {\sqrt{2/\pi}\,\Gamma(N)\log N/\sqrt N}
 =
 1+O(N^{-1/2}),
\end{equation}
and hence
\begin{equation}
\label{eq:distribution-ratio-limit}
 \lim_{N\to\infty}
 \frac{\mathcal N_G^+(N)}
      {\Gamma(N)\log N/\sqrt N}
 =
 \sqrt{\frac2\pi}.
\end{equation}
\end{theorem}

\begin{proof}
Proposition~\ref{prop:distribution-phase-sum} gives
\[
 2\Sigma(N)
 =
 \sqrt{\frac2\pi}\,F_N\sqrt N\log N+O(F_N).
\]
Insert this into
\eqref{eq:distribution-complete-matching} and use
$F_N=\Gamma(N)/N$. This proves
\eqref{eq:distribution-main-asymptotic}.
Dividing by its positive leading term gives
\eqref{eq:distribution-relative-error} and
\eqref{eq:distribution-ratio-limit}.

The counting convention is unchanged: upper non-real zeros
carry their holomorphic multiplicities, and each real prime
in $[3,N]$ carries weight one.
\end{proof}

\subsection{The Gaussian height law}

For $M\ge0$, define the truncated non-real count
\begin{equation}
\label{eq:distribution-height-count}
 Z_N(M)
 =
 \sum_{\substack{
 G(t)=0\\
 3\le\Re t \le N\\
 0<\Im t \le M\sqrt N}}
 m_G(t ).
\end{equation}
In particular, $Z_N(0)=0$; real primes are excluded.

\begin{theorem}[Half-normal height distribution]
\label{thm:distribution-height-law}
For every fixed $M>0$,
\begin{equation}
\label{eq:distribution-truncated-zero-count}
 Z_N(M)
 =
 \frac{2F_N\sqrt N\log N}{\pi}
       \int_0^M e^{-t^2/2}\,dt
 +O_M(F_N\log N).
\end{equation}
Consequently,
\begin{equation}
\label{eq:distribution-height-ratio}
 \frac{Z_N(M)}{\mathcal N_G^+(N)}
 =
 \operatorname{erf}\left(\frac M{\sqrt2}\right)
 +O_M(N^{-1/2}).
\end{equation}
The complementary strict tail satisfies
\begin{equation}
\label{eq:distribution-height-tail}
 \frac{1}{\mathcal N_G^+(N)} 
 \displaystyle
 \sum_{\substack{
 G(t )=0\\
 3\le\Re t \le N\\
 \Im t >M\sqrt N}}
 m_G(t)
 =
 \operatorname{erfc}\left(\frac M{\sqrt2}\right)
 +O_M(N^{-1/2}).
\end{equation}
After normalization by the total non-real multiplicity,
the empirical measures of the heights $\Im t /\sqrt N$
converge weakly to the probability measure with density
\begin{equation}
\label{eq:distribution-half-normal-density}
 \sqrt{\frac2\pi}\,e^{-t^2/2},
 \qquad t\ge0.
\end{equation}
\end{theorem}

\begin{proof}
Fix $M>0$ and take $N$ sufficiently large that
$H:=M\sqrt N>1$. Proposition~3.9, with the right, lower and
upper sides included, shows that the zeros satisfying
\[
 N-1<\Re z\le N,\qquad 1\le\Im z\le H
\]
have total multiplicity
\[
 2\sum_{\substack{j\ge1\\1<y_{N,j}<H}}R_{N,j}
 +O_M(F_N).
\]
This application uses its boundary-collar conclusion;
it does not assume that either boundary line is zero-free.

The remaining zeros counted by $Z_N(M)$ are partitioned
between
\[
 3\le\Re z\le N-1,\qquad 0<\Im z\le H
\]
and
\[
 N-1<\Re z\le N,\qquad 0<\Im z<1.
\]
The first population is bounded by
$\mathcal N_G^+(N-1)$. Theorem~
\ref{thm:distribution-complete-count} and the Gamma
recurrence give
\[
 \frac{F_{N-1}}{F_N}=\frac{N}{(N-1)^2},
 \qquad
 \mathcal N_G^+(N-1)
 =
 O\left(\frac{F_N\log N}{\sqrt N}\right).
\]
The second population is at most
$E_{\mathrm{low}}(N)=O(F_N\log N)$ by
Theorem~\ref{thm:exhaustion-complete-divisor}.
This partition places the line $\Re z=N-1$ in the earlier
strip and the line $\Im z=1$ in the last-strip count.

There are $O(\log N)$ phase levels with
$0<y_{N,j}\le1$, since $\Theta_N(1)=O(\log N)$.
Each has amplitude at most $F_N$.
There is at most one phase level exactly at height $H$,
also of amplitude at most $F_N$.
We may therefore replace the phase range $1<y_{N,j}<H$
by $0<y_{N,j}\le H$ at a cost $O(F_N\log N)$.
Thus
\[
 Z_N(M)
 =
 2\sum_{\substack{j\ge1\\y_{N,j}\le M\sqrt N}}R_{N,j}
 +O_M(F_N\log N).
\]
Equation \eqref{eq:distribution-truncated-phase-sum}
proves \eqref{eq:distribution-truncated-zero-count}.

Divide by \eqref{eq:distribution-main-asymptotic}.
The resulting leading coefficient is
\[
 \frac{2/\pi}{\sqrt{2/\pi}}
 =
 \sqrt{\frac2\pi},
\]
and the relative error is $O_M(N^{-1/2})$.
Using
\[
 \operatorname{erf}(u)
 =
 \frac2{\sqrt\pi}\int_0^u e^{-v^2}\,dv
\]
and the substitution $t=\sqrt2\,v$ proves
\eqref{eq:distribution-height-ratio}.

The total upper non-real multiplicity is
$\mathcal N_G^+(N)-\pi(N)+1$. Therefore the numerator of
the strict tail in \eqref{eq:distribution-height-tail}
is exactly
\[
 \mathcal N_G^+(N)-\pi(N)+1-Z_N(M).
\]
The elementary bound $\pi(N)\le N$, together with the
factorial growth of $F_N$, gives
\[
 \frac{\pi(N)-1}{\mathcal N_G^+(N)}
 =o(N^{-1/2}).
\]
Equation \eqref{eq:distribution-height-tail} follows from
\eqref{eq:distribution-height-ratio} and
$\operatorname{erfc}=1-\operatorname{erf}$.

To specify the probability normalization, for a Borel set
$B\subset[0,\infty)$ put
\[
 \nu_N(B)
 =
 \frac{1}
 {\mathcal N_G^+(N)-\pi(N)+1}
 \displaystyle
 \sum_{\substack{
 G(t)=0\\
 3\le\Re t \le N,\ \Im t >0\\
 \Im t /\sqrt N\in B}}
 m_G(t) .
\]
For sufficiently large $N$ this is a probability measure.
The denominator is asymptotic to $\mathcal N_G^+(N)$,
so \eqref{eq:distribution-height-ratio} gives convergence
of its distribution function at every $M>0$.
At $M=0$ both the non-real empirical distribution function
and its limit vanish.

The limiting function is continuous and tends to one,
because
\[
 \sqrt{\frac2\pi}
 \int_0^\infty e^{-t^2/2}\,dt=1.
\]
It follows that $\nu_N$ converges weakly to the measure
in \eqref{eq:distribution-half-normal-density}.
Explicitly, convergence on finite intervals follows by
subtracting distribution functions. The complementary
tail law gives tightness. A bounded continuous test
function can then be approximated by step functions on
a sufficiently large compact interval, with both tails
uniformly small.

All height limits above first take $N\to\infty$ with
$M$ fixed. Letting $M\to\infty$ afterwards yields the
vanishing complementary tail. No assertion for a growing
choice $M=M(N)$ is required.
\end{proof}

The height theorem concerns weak convergence of the
multiplicity-weighted empirical measures. Including the real
primes as point masses at height zero with their prescribed
weight gives the same limit, since their normalized total
weight tends to zero.

\subsection{Horizontal concentration and simplicity}

\begin{corollary}[Concentration in the final unit strip]
\label{cor:distribution-last-strip}
Let
\[
 A_N
 =
 \sum_{\substack{
 G(t)=0\\
 N-1<\Re t \le N\\
 \Im t >0}}
 m_G(t).
\]
Then
\begin{equation}
\label{eq:distribution-last-strip}
 \frac{A_N}{\mathcal N_G^+(N)}
 =
 1+O(N^{-1}).
\end{equation}
\end{corollary}

\begin{proof}
The closed-strip convention gives the exact identity
\[
 A_N
 =
 \mathcal N_G^+(N)-\mathcal N_G^+(N-1)
 -\bigl(\pi(N)-\pi(N-1)\bigr).
\]
In particular, all non-real zeros on $\Re z=N-1$ are
removed by the second term, consistently with the strict
left boundary in the definition of $A_N$.

Theorem~\ref{thm:distribution-complete-count} and
$F_{N-1}/F_N=N/(N-1)^2$ imply
\[
 \frac{\mathcal N_G^+(N-1)}
      {\mathcal N_G^+(N)}
 =O(N^{-1}).
\]
The prime increment is at most one, and its normalized
contribution is smaller than this bound. This proves
\eqref{eq:distribution-last-strip}.
\end{proof}

\begin{corollary}[Dominance of simple matched zeros]
\label{cor:distribution-simplicity}
The exceptional populations satisfy
\begin{equation}
\label{eq:distribution-exceptional-proportion}
 \frac{E_{\mathrm{small}}(N)+E_{\mathrm{low}}(N)}
      {\mathcal N_G^+(N)}
 =
 O(N^{-1/2}).
\end{equation}
The total multiplicity of nonsimple upper non-real zeros
in $3\le\Re z\le N$ is also an $O(N^{-1/2})$ proportion
of $\mathcal N_G^+(N)$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:exhaustion-complete-divisor} bounds the
exceptional populations by $O(F_N\log N)$.
Theorem~\ref{thm:distribution-complete-count} gives a total
of order $F_N\sqrt N\log N$, proving
\eqref{eq:distribution-exceptional-proportion}.

Every zero counted by $M(N)$ is simple for sufficiently
large $N$, by Proposition~3.7. Every nonsimple upper
non-real zero therefore belongs to one of the two
exceptional populations. Its multiplicity is included in
their bounds, proving the second assertion.
\end{proof}

Thus the complete divisor concentrates horizontally in its
final unit strip, while its vertical distribution has the
half-normal limit after scaling by $\sqrt N$.
The comparison with the principal Wilson corridor is taken
up in Section~\ref{sec:principal-wilson-corridor}.

\begin{corollary}[Two-sided zero count and Gaussian height law]
\label{cor:two-sided-count}
For integers $N\ge 3$, define
\[
\mathcal N_G^{\mathrm{all}}(N)
=
\sum_{\substack{
G(t )=0\\
3\le\Re t \le N\\
\Im t \ne0
}}
m_G(t)
+\pi(N)-1.
\]
Thus non-real zeros in both half-planes are counted
with their holomorphic multiplicities, whereas each
real prime is counted once.

Then
\begin{equation}\label{eq:two-sided-exact}
\mathcal N_G^{\mathrm{all}}(N)
=
2\mathcal N_G^+(N)-\pi(N)+1.
\end{equation}
Consequently, as $N\to\infty$ through the integers,
\begin{equation}\label{eq:two-sided-asymptotic}
\mathcal N_G^{\mathrm{all}}(N)
=
\sqrt{\frac{8}{\pi}}\,
\frac{\Gamma(N)}{\sqrt N}\log N
+
O\left(
\frac{\Gamma(N)}{N}\log N
\right).
\end{equation}

Moreover, the empirical probability measures of the
signed, rescaled imaginary parts
\[
\frac{\Im t}{\sqrt N},
\]
with the above counting weights, converge weakly
to the standard normal distribution
\[
\frac{1}{\sqrt{2\pi}}e^{-t^2/2}\,dt,
\qquad t\in\mathbb R.
\]
Equivalently, for every fixed real $M$, the
proportion of counted zeros satisfying
$\Im t \le M\sqrt N$ tends to
\[
\frac{1}{\sqrt{2\pi}}
\int_{-\infty}^{M}e^{-t^2/2}\,dt.
\]
\end{corollary}

\begin{proof}
Since $G(\overline z)=\overline{G(z)}$, every
non-real zero occurs with its complex conjugate,
and the two have the same holomorphic multiplicity.
The definition of $\mathcal N_G^+(N)$ therefore
gives the exact identity
\eqref{eq:two-sided-exact}.

Theorem~\ref{thm:distribution-complete-count} and the elementary bound
$\pi(N)\le N$ imply
\[
\mathcal N_G^{\mathrm{all}}(N)
=
\sqrt{\frac{8}{\pi}}\,
\frac{\Gamma(N)}{\sqrt N}\log N
+
O\left(
\frac{\Gamma(N)}{N}\log N
\right),
\]
since $N=O(\Gamma(N)\log N/N)$.

For the distributional assertion, let
\[
U_N=\mathcal N_G^+(N)-\pi(N)+1
\]
be the total multiplicity of upper non-real
zeros in the strip. By Theorem~\ref{thm:distribution-complete-count},
\[
\frac{U_N}{\mathcal N_G^{\mathrm{all}}(N)}
\longrightarrow\frac12,
\qquad
\frac{\pi(N)-1}
{\mathcal N_G^{\mathrm{all}}(N)}
\longrightarrow0.
\]

Theorem~\ref{thm:distribution-height-law} states that the empirical probability
measures of the positive rescaled heights,
normalized by $U_N$, converge weakly to the
half-normal distribution with density
\[
\sqrt{\frac2\pi}e^{-t^2/2},
\qquad t\ge0.
\]

By conjugation symmetry, the lower-half-plane
empirical measures are the reflections of these
measures. The upper and lower populations each
have asymptotic weight one half, while the real
prime zeros have vanishing relative weight.

Their combined weak limit therefore has density
\[
\frac12\sqrt{\frac2\pi}e^{-t^2/2}
=
\frac1{\sqrt{2\pi}}e^{-t^2/2}
\]
on each half-line. This is the standard normal
distribution.
\end{proof}

\begin{remark}
The same asymptotic estimate
\eqref{eq:two-sided-asymptotic} holds if distinct
non-real zeros are counted once, rather than with
holomorphic multiplicity. Indeed, Corollary~5.9
bounds the total multiplicity of nonsimple upper
zeros by $O(\Gamma(N)\log N/N)$, and conjugation
gives the same bound in the lower half-plane.
The limiting Gaussian height law is unchanged.
\end{remark}

\section{The principal Wilson corridor}
\label{sec:principal-wilson-corridor}

We construct a principal near-real divisor by continuation of
the increasing real inverse of $W$. This construction is
independent of the original Type and Family assignments.
At removable points we use the continued value of $S$;
poles are excluded from its sublevel sets.

\subsection{The principal inverse-Wilson branch}

Write
\[
 B(x)=W'(x)
\]
on an eventual positive real interval.

\begin{lemma}[Uniform principal inverse]
\label{lem:corridor-principal-inverse}
The function $W$ is eventually strictly increasing and
strictly convex on the positive real axis, and
\[
 B(a)\sim F_a\log a,\qquad B(a)\longrightarrow\infty.
\]
Moreover,
\begin{equation}
\label{eq:corridor-local-derivative}
 \sup_{|z-a|\le4/B(a)}
 \left|\frac{W'(z)}{B(a)}-1\right|
 =
 O\left(\frac{\log a}{B(a)}\right)
 \longrightarrow0.
\end{equation}
For every sufficiently large real $a$ and $|w|<3/2$, the
equation
\[
 W(z)=W(a)+w
\]
has exactly one solution in $D(a,2/B(a))$, counted with
multiplicity.

These local inverses glue to a holomorphic injective map
$\Psi$ on
\[
 \bigcup_{r>r_*}D(r,3/2)
\]
for a sufficiently large real $r_*$. In particular, its
domain contains the half-strip
\[
 \{w:\Re w>r_*,\ |\Im w|<3/2\}.
\]
It satisfies
\begin{equation}
\label{eq:corridor-principal-inverse-identities}
 W(\Psi(w))=w,\qquad
 \Psi(\overline w)=\overline{\Psi(w)},
\end{equation}
and, uniformly for $|w|<3/2$,
\begin{align}
 |\Psi(W(a)+w)-a|
 &\le\frac{2|w|}{B(a)},
 \label{eq:corridor-inverse-displacement}\\
 \Psi'(W(a)+w)
 &=\frac{1+O(\log a/B(a))}{B(a)}.
 \label{eq:corridor-inverse-derivative}
\end{align}
\end{lemma}

\begin{proof}
On the positive axis, Lemma~3.1 gives
\[
 q(a)=\log a+O(a^{-1}),\qquad
 0<q'(a)\le a^{-1}+2a^{-2}.
\]
The exact derivative identities are
\[
 W'(z)=F(z)q(z)-z^{-2},
 \qquad
 W''(z)=F(z)\bigl(q(z)^2+q'(z)\bigr)+2z^{-3}.
\]
The monotonicity and elementary factorial growth of $F_a$
therefore imply
\[
 B(a)\sim F_a\log a\longrightarrow\infty.
\]
Also $W''(a)>0$, and $W'(a)>0$ eventually.

For $|z-a|\le4/B(a)$, the disk lies in $\Re z\ge a-1$
for sufficiently large $a$. Lemma~3.1 gives
\[
 q(z)=q(a)+O\left(\frac1{aB(a)}\right),
 \qquad |q(z)|=O(\log a).
\]
Integration along the segment from $a$ to $z$ yields
\[
 L(z)-L(a)=O\left(\frac{\log a}{B(a)}\right),
 \qquad
 \frac{F(z)}{F_a}
 =
 1+O\left(\frac{\log a}{B(a)}\right).
\]
Substitution into $W'=Fq-z^{-2}$ proves
\eqref{eq:corridor-local-derivative}.

Put
\[
 \epsilon_a=
 \sup_{|z-a|\le4/B(a)}
 \left|\frac{W'(z)}{B(a)}-1\right|.
\]
On this disk,
\[
 W(a+h)-W(a)=B(a)h+\mathcal R_a(h),
 \qquad
 |\mathcal R_a(h)|\le\epsilon_a B(a)|h|.
\]
On $|h|=2/B(a)$ and for $|w|<3/2$,
\[
 |B(a)h-w|\ge2-|w|>\frac12,
 \qquad
 |\mathcal R_a(h)|\le2\epsilon_a.
\]
Eventually $\epsilon_a<1/4$. Rouch\'e's theorem gives
exactly one solution in $D(a,2/B(a))$. Equation
\eqref{eq:corridor-local-derivative} also makes $W'$
nonzero there. The implicit-function theorem and
uniqueness consequently give a holomorphic local inverse
on the entire target disk. Conjugation gives its symmetry.

At its solution,
\[
 |w|\ge B(a)(1-\epsilon_a)|z-a|,
\]
which proves \eqref{eq:corridor-inverse-displacement}.
Differentiating the inverse identity proves
\eqref{eq:corridor-inverse-derivative}.

For every sufficiently large real target $r$, take its
unique increasing real preimage $a$ and regard the
preceding inverse as a function on $D(r,3/2)$.
Two overlapping target disks have a connected overlap
containing an open real interval. On that interval both
branches equal the increasing real inverse of $W$.
The identity theorem makes them agree on the whole
overlap. They therefore glue to $\Psi$ on the stated
union. Finally, $W\circ\Psi=\mathrm{id}$ proves
injectivity.
\end{proof}

The word principal will refer to this real-normalized
inverse. No global injectivity of $W$ is asserted.

For every sufficiently large integer $j$, put
\begin{equation}
\label{eq:corridor-anchors}
 a_j=\Psi(j),\qquad
 W(a_j)=j,\qquad b_j=B(a_j),
\end{equation}
and define
\begin{equation}
\label{eq:corridor-cells}
 Q_j=\left\{w:|\Re w-j|<\frac12,\ |\Im w|<1\right\},
 \qquad V_j=\Psi(Q_j).
\end{equation}
Here $b_j$ denotes a local slope and is distinct from
the matching parameter $B_N$ of Section~\ref{sec:global-inverse-geometry}.
Since
\[
 \max_{w\in\overline{Q_j}}|w-j|=\frac{\sqrt5}{2}<\frac32,
\]
all closures and boundary arguments below lie inside a
larger inverse-coordinate domain.

\subsection{The principal cell dichotomy}

\begin{lemma}[Strict cell boundary]
\label{lem:corridor-cell-boundary}
For every sufficiently large integer $j$,
\begin{equation}
\label{eq:corridor-cell-boundary}
 |\sin(\pi W(z))|>|\sin(\pi z)|
 \qquad(z\in\partial V_j).
\end{equation}
\end{lemma}

\begin{proof}
Write $w=u+i\eta\in\partial Q_j$ and
$\Psi(w)=x+iy$. Real symmetry and
\eqref{eq:corridor-inverse-derivative} give
\[
 |y|
 \le\int_0^{|\eta|}|\Psi'(u+it)|\,dt
 \le\frac{2|\eta|}{b_j}
\]
for sufficiently large $j$.

On a vertical side, $u=j\pm1/2$. If $\eta\ne0$, then
$|y|<|\eta|$, and
\[
 |\sin(\pi w)|^2
 =1+\sinh^2(\pi\eta)
 >1+\sinh^2(\pi y)
 \ge|\sin(\pi\Psi(w))|^2.
\]
If $\eta=0$, equality could hold only if $x$ were a
half-integer. The classical formula
\[
 \Gamma\left(n+\frac12\right)
 =
 \frac{(2n)!}{4^n n!}\sqrt\pi
 \qquad(n\ge0)
\]
shows that $W$ has an irrational value at every positive
half-integer. It therefore cannot equal the rational
target $j\pm1/2$. Thus these real boundary points also
give strict inequality.

On a horizontal side, $|\eta|=1$, so
\[
 |\sin(\pi w)|\ge\sinh\pi,\qquad
 |\sin(\pi\Psi(w))|
 \le\cosh(2\pi/b_j)<\sinh\pi
\]
for sufficiently large $j$. This proves
\eqref{eq:corridor-cell-boundary}.
Its positive margin may depend on the cell.
\end{proof}

\begin{theorem}[Principal cell dichotomy]
\label{thm:corridor-cell-dichotomy}
For every sufficiently large integer $j$, the following
alternatives hold.

If $a_j\notin\mathbb Z$, then
\[
 D_j=V_j\cap\{|S|<1\}
\]
is a simply connected domain compactly contained in $V_j$.
Its boundary $C_j$ is a full compact regular Jordan
component of $|S|=1$. The map
\[
 S:D_j\longrightarrow\mathbb D,
 \qquad \mathbb D=\{\lambda:|\lambda|<1\},
\]
is conformal and extends biholomorphically across the
boundary. The curve has exactly two real crossings and
contains precisely one simple conjugate pair of
Goodspeed zeros, one on each sine sheet.

If $a_j=p\in\mathbb Z$, then $p$ is prime,
$V_j\cap\{|S|\le1\}$ is empty, with removable values
included, and the only Goodspeed zero in $V_j$ is the
real double zero $p$.

In either case, each sheet factor $f_\varepsilon$ has
exactly one simple zero in $V_j$, and $G$ has exactly
two zeros there with multiplicity.
\end{theorem}

\begin{proof}
Put
\[
 H_\lambda(z)
 =
 \sin(\pi W(z))-\lambda\sin(\pi z).
\]
Lemma~\ref{lem:corridor-cell-boundary} and compactness
give $\epsilon_j>0$ such that
\[
 |\sin(\pi W(z))|
 >(1+\epsilon_j)|\sin(\pi z)|
 \qquad(z\in\partial V_j).
\]
For every $|\lambda|<1+\epsilon_j$, Rouch\'e's theorem
therefore gives exactly one zero of $H_\lambda$ in
$V_j$, counted with multiplicity. Indeed, in the target
coordinate, $\sin(\pi W)$ has precisely the simple
zero $w=j$. Every zero so obtained is consequently
simple.

A common zero of $\sin(\pi W(z))$ and $\sin(\pi z)$
in $V_j$ must be a positive integer at which $W$ is
integral, hence a prime by Lemma~2.1. Its $W$-value
belongs to $Q_j$, so it equals $j$, and the point must
be $a_j$.

Suppose first that $a_j\notin\mathbb Z$. There are no
common zeros. The unique zero of $H_\lambda$ is
therefore a simple solution of $S=\lambda$.
The implicit-function theorem and uniqueness give a
holomorphic map
\[
 \chi_j:\{|\lambda|<1+\epsilon_j\}\longrightarrow V_j,
 \qquad S(\chi_j(\lambda))=\lambda.
\]
It is injective, and both $\chi_j'$ and $S'$ are
nonzero along its image. Every point of $V_j$ with
$|S|<1$ solves one of these equations, so
\[
 D_j=\chi_j(\mathbb D),\qquad
 C_j=\chi_j(\partial\mathbb D).
\]
The larger parameter disk proves compact containment
and conformal extension across the boundary.
Thus $C_j$ is a regular analytic Jordan curve.

Moreover,
\[
 \{|S|=1\}\cap V_j=C_j.
\]
The compact curve is closed in the global unit-level
set, and the displayed identity makes it relatively
open there. Since it is connected, it is a full
connected component of that level set.

Conjugation and uniqueness imply
$\chi_j(\overline\lambda)=\overline{\chi_j(\lambda)}$.
The points $\chi_j(-1)$ and $\chi_j(1)$ are real.
Conversely, a real point of $C_j$ has real unit
$S$-value and must be one of these points. Their
boundary tangents are nonzero and purely imaginary,
so these are transverse real crossings.

The points $\chi_j(i)$ and $\chi_j(-i)$ are distinct,
non-real and conjugate. They are simple Goodspeed
zeros, since $\sin(\pi z)\ne0$ there and
\[
 \pi^2G(z)=\sin^2(\pi z)(1+S(z)^2),
 \qquad S'(z)\ne0.
\]
Taking $\lambda=i$ and $\lambda=-i$ in the Rouch\'e
count shows that there are no further Goodspeed
zeros in the cell.

Suppose instead that $a_j=p$ is an integer. It is
prime, and it is a zero of $H_\lambda$ for every
$\lambda$. Uniqueness excludes every other solution
for $|\lambda|\le1$. At the removable point,
\[
 S(p)=(-1)^{j-p}b_j,\qquad |S(p)|=b_j>1.
\]
Thus no point of $V_j$, including the removable
point, has $|S|\le1$. Poles have infinite modulus
and give no exception. The choices $\lambda=\pm i$
show that each sheet factor has precisely its simple
zero at $p$, so the only zero of $G$ is the double
zero $p$.

These same choices give the total multiplicity two
in both cases.
\end{proof}

\subsection{Confinement and complete normal generation}

\begin{proposition}[Principal normal pairs]
\label{prop:corridor-normal-generation}
For every sufficiently large noninteger anchor $a_j$,
the entire closed domain $\overline{D_j}$ lies in the
same open integer strip as $a_j$. Uniformly on this
closed domain,
\begin{equation}
\label{eq:corridor-anchor-relative-localization}
 |z-a_j|\le\frac{2|\sin(\pi a_j)|}{b_j}.
\end{equation}

The domain $D_j$ contains a unique strict real minimum
$x_j$ of $G$, with $G''(x_j)>0$. Put $g_j=G(x_j)>0$.
There are conjugate complete normal branches
\[
 z_j^\pm:[0,\sqrt{g_j}]\longrightarrow\overline{D_j}
\]
such that
\begin{equation}
\label{eq:corridor-normal-branches}
 G(z_j^\pm(t))=g_j-t^2,\qquad z_j^\pm(0)=x_j.
\end{equation}
For $0<t\le\sqrt{g_j}$, the branches lie respectively
in the upper and lower half-planes and have
$G'(z_j^\pm(t))\ne0$. Their endpoints are the two
simple Goodspeed zeros on $C_j$.
Different cells give different pairs.
\end{proposition}

\begin{proof}
Fix a noninteger anchor and put
\[
 f_0=\sin(\pi a_j)\ne0,\qquad g_0=\frac{f_0^2}{\pi^2}.
\]
For $z\in\overline{D_j}$, write $v=W(z)-j$.
Since $|\Re v|<1/2$,
\[
 |\sin(\pi v)|^2
 =
 \sin^2(\pi\Re v)+\sinh^2(\pi\Im v)
 \ge4|v|^2.
\]
The derivative of $\sin(\pi z)$ is uniformly bounded
on the shrinking disks containing the cells.
Using $|S|\le1$ and
\eqref{eq:corridor-inverse-displacement}, we obtain
\[
 2|v|
 \le|\sin(\pi z)|
 \le |f_0|+C|z-a_j|
 \le |f_0|+\frac{2C}{b_j}|v|.
\]
For sufficiently large $j$, this implies
\begin{equation}
\label{eq:corridor-relative-sine-estimate}
 |v|\le|f_0|,\qquad
 |z-a_j|\le\frac{2|f_0|}{b_j},\qquad
 \frac{\sin(\pi z)}{f_0}=1+O(b_j^{-1}).
\end{equation}
In particular,
\[
 |z-a_j|
 \le
 \frac{2\pi}{b_j}\operatorname{dist}(a_j,\mathbb Z)
 <
 \operatorname{dist}(a_j,\mathbb Z).
\]
This proves confinement to one open integer strip.
All estimates are uniform even when $a_j$ approaches
an integer.

We next record the eventual real critical-point
geometry needed for uniqueness of the minimum.
Write $Q(x)=W''(x)$. The estimates in the proof of
Lemma~\ref{lem:corridor-principal-inverse} give
\[
 B(x)\sim F_x\log x,\qquad
 Q(x)\sim F_x(\log x)^2,\qquad
 \frac{Q(x)}{B(x)^2}\longrightarrow0.
\]
Define, on an eventual real interval,
\[
 \vartheta(x)
 =
 W(x)+\frac1{2\pi}
 \arcsin\left(\frac{\sin(2\pi x)}{B(x)}\right),
\]
using the principal real arcsine. Direct differentiation
gives
\[
 |\vartheta'(x)-B(x)|
 \le
 \frac{\sqrt{1+(Q(x)/(2\pi B(x)))^2}}
      {\sqrt{B(x)^2-1}}
 =o(1).
\]
Thus $\vartheta$ is strictly increasing.

At a real critical point of $G$,
\[
 \sin(2\pi W(x))
 =
 -\frac{\sin(2\pi x)}{B(x)}
\]
and
\[
 G''(x)
 =
 2B(x)^2\cos(2\pi W(x))
 +2\cos(2\pi x)
 -\frac{Q(x)}{\pi B(x)}\sin(2\pi x).
\]
The last two terms have absolute value at most
$\sqrt{4+(Q(x)/(\pi B(x)))^2}$, whereas the first
has absolute value at least
$2B(x)\sqrt{B(x)^2-1}$. The preceding asymptotics
therefore give the strict eventual inequality
\begin{equation}
\label{eq:corridor-critical-dominance}
 2B(x)\sqrt{B(x)^2-1}
 >
 \sqrt{4+\left(\frac{Q(x)}{\pi B(x)}\right)^2}.
\end{equation}
Hence every sufficiently far-right real critical
point is nondegenerate, and it is a minimum precisely
when $\vartheta(x)\in\mathbb Z$.

Since $\vartheta-W\to0$, its values at the real
endpoints $W(x)=j\pm1/2$ straddle $j$.
Strict monotonicity gives one minimum in the real
Wilson cell. Also $|\vartheta-W|<1/4$ eventually;
any integer value of $\vartheta$ in this cell must
therefore equal $j$. Thus the minimum is unique.

To locate it in $D_j$ and prove normal completion,
use the conformal coordinate $\lambda=S(z)$ and
its inverse $\chi_j$. Put
\[
 u_j(\lambda)
 =
 \frac{\sin(\pi\chi_j(\lambda))}{f_0}.
\]
This is holomorphic on a neighbourhood of the closed
unit disk, and \eqref{eq:corridor-relative-sine-estimate}
gives
\[
 G(\chi_j(\lambda))
 =
 g_0u_j(\lambda)^2(1+\lambda^2),
 \qquad
 e_j:=\sup_{|\lambda|\le1}|u_j(\lambda)^2-1|
 =O(b_j^{-1}).
\]

For $|\lambda|=1$ and $0<\tau\le1$,
\begin{equation}
\label{eq:corridor-normal-rouche-inequality}
 |1+\lambda^2|\le2|1+\lambda^2-\tau|.
\end{equation}
Indeed, if $v=1+\lambda^2$, then
$|v|^2=2\Re v$ and $|v|\le2$. Consequently,
\[
 |v-\tau|^2
 =(1-\tau)|v|^2+\tau^2
 \ge(1-\tau/2)^2|v|^2
 \ge\frac14|v|^2.
\]

For $0<r\le g_0$, set $\tau=r/g_0$.
On the unit circle, the difference between
$G(\chi_j(\lambda))-r$ and
$g_0(1+\lambda^2-\tau)$ has modulus at most
\[
 g_0e_j|1+\lambda^2|
 \le2g_0e_j|1+\lambda^2-\tau|.
\]
Eventually $2e_j<1$. Rouch\'e's theorem shows that
$G-r$ has exactly two zeros in $D_j$, counted with
multiplicity, and no zero on $C_j$, for every
$0<r\le g_0$.

The real interval $D_j\cap\mathbb R$ has endpoints
$\chi_j(-1)$ and $\chi_j(1)$. At either endpoint,
\[
 G=2g_0(1+O(b_j^{-1}))>g_0,
\]
whereas $G(a_j)=g_0$. Its real minimum is therefore
attained in the interior and is positive, since the
cell has no real Goodspeed zero. The critical-point
argument above proves uniqueness and positive second
derivative. Denote the minimum by $x_j$ and its value
by $g_j$, so $0<g_j\le g_0$.

At $r=g_j$, the zero $x_j$ of $G-g_j$ has order two
and exhausts its two-zero count in $D_j$.
For $0<r<g_j$, neither zero of $G-r$ is real.
They are conjugate and simple: a multiple non-real
zero together with its conjugate would contribute
multiplicity at least four.

The unique upper zero consequently depends
analytically on $r\in(0,g_j)$, with its conjugate
giving the lower zero. Neither continuation can
escape through $C_j$, where $G-r$ has no zero for
positive $r\le g_j$. Compactness shows that both
zeros tend to $x_j$ as $r\uparrow g_j$. As
$r\downarrow0$, they tend to the respective upper
and lower simple zeros on $C_j$.

Finally, locally at $x_j$,
\[
 G(z)-g_j=(z-x_j)^2H_j(z),
 \qquad H_j(x_j)=\frac12G''(x_j)>0.
\]
A holomorphic square root of $H_j$, positive at
$x_j$, makes $(z-x_j)\sqrt{H_j(z)}$ a conformal
coordinate. The substitution $r=g_j-t^2$ therefore
gives the two normal branches at their common
starting point. Their regularity for $t>0$ follows
from $G'\ne0$, including at the simple endpoints.

Confinement holds for the entire branches by
\eqref{eq:corridor-anchor-relative-localization}.
Distinct target cells have disjoint images under
$\Psi$, so their pairs are distinct.
\end{proof}

\subsection{Corridor exhaustion and exact counting}

Choose a sufficiently large absolute $X_0$ and define
\begin{equation}
\label{eq:corridor-definition}
 \mathcal T
 =
 \left\{x+iy:x\ge X_0,\quad
 0<|y|\le\frac1{3B(x)}\right\}.
\end{equation}

\begin{theorem}[Exhaustion of the principal corridor]
\label{thm:corridor-exhaustion}
For a suitable choice of $X_0$, every point of
$\mathcal T$ with $|S|=1$ belongs to one of the
components $C_j$ constructed above.
Conversely, for all sufficiently large $j$,
\[
 C_j\setminus\mathbb R\subset\mathcal T,
 \qquad
 \overline{D_j}\setminus\mathbb R\subset\mathcal T.
\]
Thus the upper Goodspeed zeros in the corridor are
exactly the corresponding principal normal endpoints.
There are no non-real corridor zeros on sufficiently
large integer vertical lines.
\end{theorem}

\begin{proof}
Uniformly for $|y|\le1/(3B(x))$, equation
\eqref{eq:corridor-local-derivative} gives
\[
 W(x+iy)
 =
 W(x)+iyB(x)
 +O\left(\frac{\log x}{B(x)}\right).
\]
In particular, $|\Im W(x+iy)|\le1/3+o(1)$.

Choose an integer $j$ nearest to $\Re W(x+iy)$.
Then
\[
 |j-W(x)|\le\frac12+o(1).
\]
The same local derivative estimate on the real
interval $[x-B(x)^{-1},x+B(x)^{-1}]$ shows that
its Wilson image contains
\[
 [W(x)-1+o(1),\,W(x)+1+o(1)].
\]
Strict monotonicity therefore supplies the real
anchor $a_j$ in this interval, with
\[
 |a_j-x|\le\frac{1/2+o(1)}{B(x)},
 \qquad
 \frac{b_j}{B(x)}=1+o(1).
\]
Consequently,
\[
 |x+iy-a_j|
 \le\frac{5/6+o(1)}{B(x)}<\frac2{b_j},
 \qquad
 |W(x+iy)-j|<\frac32.
\]
The local uniqueness in
Lemma~\ref{lem:corridor-principal-inverse}
identifies this point with the principal inverse
$\Psi(W(x+iy))$.

Its target satisfies $|\Im W|<1$ and
$|\Re W-j|\le1/2$. At a unit-level point, equality
in the latter condition is excluded by
Lemma~\ref{lem:corridor-cell-boundary}.
The point therefore lies in $V_j$.
Theorem~\ref{thm:corridor-cell-dichotomy} places
it on $C_j$; prime cells have no unit-level point.
This proves forward exhaustion.

Conversely, take $z=x+iy\in\overline{D_j}$ and
write $W(z)=u+i\eta$. The inverse construction gives
$|y|=O(b_j^{-1})$. Since $|S(z)|\le1$,
\[
 \sinh(\pi|\eta|)
 \le|\sin(\pi W(z))|
 \le|\sin(\pi z)|
 \le\cosh(\pi y)
 =1+O(b_j^{-2}).
\]
Recall that
\[
 h_0=\frac{\operatorname{arsinh}(1)}{\pi}<\frac13.
\]
It follows that $|\eta|\le h_0+O(b_j^{-2})$.

The vertical target segment from $u$ to $u+i\eta$
lies in $Q_j$. Since $\Psi(u)$ is real,
\[
 |y|
 \le\int_0^{|\eta|}|\Psi'(u+it)|\,dt
 \le\frac{1+o(1)}{b_j}|\eta|.
\]
Also $B(x)/b_j=1+o(1)$ uniformly on the cell.
Hence
\begin{equation}
\label{eq:corridor-scaled-height-bound}
 |y|B(x)\le h_0+o(1)<\frac13.
\end{equation}
For sufficiently large anchors, the whole closed
domain lies to the right of $X_0$. This proves
the converse inclusions.

Every non-real Goodspeed zero has $|S|=1$.
The final assertion now follows from the
integer-strip confinement in
Proposition~\ref{prop:corridor-normal-generation}.
\end{proof}

\begin{theorem}[Exact principal-corridor count]
\label{thm:corridor-exact-count}
For every sufficiently large integer $k$, the number
of upper corridor zeros in $k<\Re z<k+1$ is
\begin{equation}
\label{eq:corridor-unit-strip-count}
 \lceil W(k+1)\rceil-\lfloor W(k)\rfloor-1
 =
 \lfloor W(k+1)\rfloor-\lfloor W(k)\rfloor
 -\mathbf1_{\mathbb P}(k+1).
\end{equation}
All these zeros are simple.

For sufficiently large integer endpoints $K<N$,
define
\begin{equation}
\label{eq:corridor-count-definition}
 T(K,N)
 =
 \sum_{\substack{
 G(t)=0\\
 K<\Re t \le N\\
 0<\Im t \le1/(3B(\Re t))}}
 m_G(t).
\end{equation}
Then
\begin{equation}
\label{eq:corridor-exact-cumulative-count}
 T(K,N)+\pi(N)-\pi(K)
 =
 \lfloor W(N)\rfloor-\lfloor W(K)\rfloor.
\end{equation}
\end{theorem}

\begin{proof}
The cell dichotomy, confinement and corridor exhaustion
give a bijection between upper corridor zeros in
$k<\Re z<k+1$ and integer Wilson levels
\[
 W(k)<j<W(k+1).
\]
Indeed, their anchors lie in this same open integer
strip, and each such anchor produces exactly one
simple upper zero there. The number of strict
integer levels is
\[
 \lceil W(k+1)\rceil-\lfloor W(k)\rfloor-1.
\]
For an integer $m\ge2$, Lemma~2.1 gives
$W(m)\in\mathbb Z$ exactly when $m$ is prime.
Thus
\[
 \lceil W(m)\rceil
 =
 \lfloor W(m)\rfloor+1-\mathbf1_{\mathbb P}(m),
\]
proving \eqref{eq:corridor-unit-strip-count}.

There are no non-real corridor zeros on the integer
vertical boundaries. We may therefore sum the
unit-strip formula over $k=K,\ldots,N-1$.
The floor terms telescope, and the prime indicators
sum to $\pi(N)-\pi(K)$. This proves
\eqref{eq:corridor-exact-cumulative-count}.
\end{proof}

The identity assigns one contribution to each selected
integer Wilson level: a noninteger anchor contributes
one upper non-real principal zero, while an integer
prime anchor contributes its real zero with weight one.
This convention is distinct from the holomorphic
multiplicity two of that real zero.

\subsection{A geometric counting index}

For sufficiently large integer endpoints $K<N$, define
\[
 \mathcal V_{K,N}
 =
 \Psi\left(
 \left\{w:
 \lfloor W(K)\rfloor+\frac12<\Re w
 <\lfloor W(N)\rfloor+\frac12,\quad
 |\Im w|<1
 \right\}\right)
\]
and
\[
 \mathcal D_{K,N}
 =
 \{z\in\mathcal V_{K,N}:|S(z)|<1\}.
\]
These domains are specified without assigning prime
labels to individual cells.

\begin{corollary}[Principal geometric index]
\label{cor:corridor-geometric-index}
With positive boundary orientation,
\begin{equation}
\label{eq:corridor-geometric-index}
 I(K,N)
 :=
 \frac1{2\pi i}
 \oint_{\partial\mathcal D_{K,N}}
       \frac{S'(z)}{S(z)}\,dz
 =
 \frac2\pi
 \iint_{\mathcal D_{K,N}}
       \frac{|S'(z)|^2}{(1+|S(z)|^2)^2}\,dA
 =
 T(K,N).
\end{equation}
Consequently,
\begin{equation}
\label{eq:corridor-geometric-deficit}
 \pi(N)-\pi(K)
 =
 \lfloor W(N)\rfloor-\lfloor W(K)\rfloor-I(K,N).
\end{equation}
\end{corollary}

\begin{proof}
The target rectangle consists of the cells with
\[
 j=\lfloor W(K)\rfloor+1,\ldots,\lfloor W(N)\rfloor
\]
and their intervening vertical interfaces.
Those interfaces are strict superlevel sets by
Lemma~\ref{lem:corridor-cell-boundary}.
The cell dichotomy therefore shows that
$\mathcal D_{K,N}$ is exactly the finite disjoint
union of the corresponding nonempty domains $D_j$.

On each such domain, $S$ is conformal onto the unit
disk and has one simple zero and no poles.
Its positively oriented boundary integral of $S'/S$
is therefore $2\pi i$. Conformal change of variables
also gives
\[
 \iint_{D_j}
 \frac{|S'(z)|^2}{(1+|S(z)|^2)^2}\,dA(z)
 =
 \int_0^{2\pi}\int_0^1
       \frac{r}{(1+r^2)^2}\,dr\,d\theta
 =
 \frac\pi2.
\]
Thus both normalized integrals count one per
nonempty principal oval. Prime cells contribute no
sublevel domain.

The selected anchors lie in $(K,N]$.
Their noninteger members correspond exactly to the
upper zeros counted by $T(K,N)$; confinement prevents
an endpoint from crossing either integer boundary.
This proves \eqref{eq:corridor-geometric-index}.
Equation \eqref{eq:corridor-geometric-deficit} follows
from \eqref{eq:corridor-exact-cumulative-count}.
\end{proof}

The index gives a geometric representation of the
arithmetic deficit. Its exact evaluation here supplies
no independent estimate for prime density.

\subsection{Comparison with the complete divisor}

\begin{corollary}[Relative size of the principal divisor]
\label{cor:corridor-relative-size}
For fixed sufficiently large integer $K$,
\begin{equation}
\label{eq:corridor-factorial-count}
 T(K,N)=F_N+O_K(N)\sim\frac{\Gamma(N)}N.
\end{equation}
Moreover,
\begin{equation}
\label{eq:corridor-relative-size}
 \frac{T(K,N)}{\mathcal N_G^+(N)}
 =
 \sqrt{\frac\pi2}\,
 \frac1{\sqrt N\log N}
 \left(1+O_K(N^{-1/2})\right).
\end{equation}
\end{corollary}

\begin{proof}
Since $W(N)=F_N+1/N$, the exact cumulative formula
and $0\le\pi(N)\le N$ give
\[
 T(K,N)
 =
 \lfloor W(N)\rfloor-\pi(N)
 -\lfloor W(K)\rfloor+\pi(K)
 =
 F_N+O_K(N).
\]
The elementary factorial lower bound from Section~\ref{sec:exhaustion}
shows that $F_N$ exceeds every fixed power of $N$,
proving \eqref{eq:corridor-factorial-count}.

Theorem~\ref{thm:distribution-complete-count} gives
\[
 \mathcal N_G^+(N)
 =
 \sqrt{\frac2\pi}\,F_N\sqrt N\log N
 \left(1+O(N^{-1/2})\right).
\]
Division proves \eqref{eq:corridor-relative-size}.
\end{proof}

The principal divisor has factorial abundance but forms
a vanishing fraction of the complete upper divisor.
Its height satisfies the uniform upper-scale estimate
\eqref{eq:corridor-scaled-height-bound}; a uniform
two-sided comparison with $1/W'(x)$ does not hold.

Indeed, for even integers $n\ge6$, the distinct factors
$2$ and $n/2$ show that
\[
 M_n:=\frac{(n-1)!}{n}\in\mathbb Z,\qquad
 W(n)=M_n+\frac1n.
\]
The local inverse estimate gives
\[
 n-a_{M_n}
 =
 \frac{1+o(1)}{nB(n)},\qquad
 b_{M_n}\sim B(n).
\]
For the upper zero $t_n$ of this noninteger-anchor
cell, \eqref{eq:corridor-anchor-relative-localization}
therefore yields
\[
 0<\Im t_n
 \le
 \frac{2|\sin(\pi a_{M_n})|}{b_{M_n}}
 =
 O\left(\frac1{nB(n)^2}\right).
\]
Since $B(\Re t_n)\sim B(n)$, these heights are
$o(1/B(\Re t_n))$.

By contrast, Theorem~\ref{thm:distribution-height-law}
describes the bulk through fixed quantiles of
$\Im t/\sqrt N$, with a half-normal limit.
These statements concern different geometric scales
and impose no single inverse-sheet description on
the complementary divisor.

Finally, full regular unit-level components, complete
normal generation and membership in the principal
corridor have been proved here as analytic properties.
Their coincidence with the original Family $(-i)$
assignment, and the exclusion of original Type~2
inheritance into these components, remain separate
classification questions.

\section{Numerical examples and further questions}
\label{sec:numerical-examples}

\subsection{Validated finite counts}

The computations in this section use the counting convention
of Section~\ref{sec:phase-straightening}: upper non-real zeros carry their holomorphic
multiplicities, each real prime in $[3,N]$ has weight one,
and both vertical boundaries are included.

The integer counts were obtained by the argument principle
applied to the sheet factors $f_\varepsilon$, using validated
complex ball arithmetic through python-flint and Arb
\cite{JohanssonArb}. The contours were conjugation-symmetric
rectangles with exact dyadic vertices. Their boundaries were
subdivided into segments with rigorously zero-free image
enclosures. In regions of strong exponential dominance, exact
factorizations separated the rapidly varying phase from a
correction lying in a zero-free disk about one. This permitted
analytic unwinding without resolving every individual turn.

A symmetric-contour count of one sheet factor has the required
normalization. Indeed,
\[
 f_-(\overline z)=\overline{f_+(z)},
\]
so it counts the complete upper non-real divisor of $G$,
together with one simple sheet zero at each real prime.
Separate vertical collars reconcile the closed-strip
boundaries, and Gamma-modulus inequalities exclude zeros
above the numerical contours.

The height-exclusion estimates also apply to the
numerical collars extending slightly left of
$\Re z=3$. Indeed, the digamma argument of
Lemma~3.1 gives, for $x>0$,
\[
\Re q(x+iy)
\ge \psi(x)-\frac1x
>\log x-\frac2x.
\]
Since $\log x-2/x>0$ for $x\ge5/2$,
the amplitude $R_x(y)$ is strictly increasing
in $x$ throughout the numerical collars,
which remain in this range.
Thus the monotonicity used in the
height-exclusion checks remains valid on
the slightly enlarged rectangles.

The saved partitions were replayed at $64$ additional bits
of precision, checking the zero-free enclosures, phase
branches, contour continuity and height exclusions.
Every count displayed below was reproduced, including
$N=20$ and $N=50$. The retained opposite-sheet checks at
$N=9,10$ were also replayed and agreed. These computations
certify integer winding counts; they do not infer counts by
rounding an asymptotic approximation.

\subsection{Comparison with the Gamma proxy}

For comparison, put
\begin{equation}
\label{eq:numerics-comparison-scales}
 P_\Gamma(N)=F_N+2\Sigma(N),
 \qquad
 A_N^{\mathrm{lead}}
 =
 \sqrt{\frac2\pi}\,
 \frac{\Gamma(N)}{\sqrt N}\log N.
\end{equation}
Theorem~\ref{thm:distribution-complete-count} evaluates the
leading scale. Proposition~\ref{prop:distribution-complete-matching}
also gives
\[
 \mathcal N_G^+(N)
 =
 P_\Gamma(N)+O(F_N\log N),
\]
since the additional $F_N$ is absorbed by this error.
The proxy and the leading term are therefore distinct
comparison quantities with the same proved remainder scale.

The proxy was evaluated by solving the lifted phase equations
$\Theta_N(y)=j\pi$ in increasing order and summing their
amplitudes. Calculations at $140$ and $180$ decimal digits
were compared. An analytic tail estimate supplied the
stopping criterion: at an exact phase endpoint
$Y=y_{N,J}\ge N$,
\begin{equation}
\label{eq:numerics-proxy-tail}
 0\le
 2\sum_{j>J}R_{N,j}
 \le
 \frac{2R_N(Y)}{\pi}
 \left(
 10\log(N+Y)+\frac{10}{N}+\frac{100}{N+Y}
 \right).
\end{equation}
To obtain this bound, the digamma series gives
\[
 -\frac{d}{dy}\log R_N(y)
 =\Im q(N+iy)
 \ge\arctan(y/N)\ge\frac\pi4>\frac1{10}
 \qquad(y\ge N).
\]
Combine the resulting exponential decay with
\[
 \Theta_N'(Y+u)
 \le
 \log(N+Y)+\frac1N+\frac{u}{N+Y}
\]
and the decreasing-amplitude integral comparison.
The integrals of $e^{-u/10}$ and $ue^{-u/10}$ are
$10$ and $100$, respectively.

In every displayed case, the numerically evaluated
right side of \eqref{eq:numerics-proxy-tail} was below
$10^{-60}$. The phase roots and the evaluation of this
bound were not interval certified. Accordingly, the proxy
columns below are high-precision numerical estimates,
whereas the count integers are validated results.

\begin{table}[htbp]
\centering
\caption{Complete counts and the two comparison quantities.
The real-valued columns are rounded numerical estimates.
The $N=50$ count is shown in rounded scientific notation;
its exact integer is retained in the computational record.
Starred ratios round to one and are not exact equalities.}
\label{tab:numerics-comparison}
\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$N$ & $\mathcal N_G^+(N)$ & $P_\Gamma(N)$
& $A_N^{\mathrm{lead}}$
& $\mathcal N_G^+/P_\Gamma$
& $\mathcal N_G^+/A_N^{\mathrm{lead}}$\\
\midrule
4  & 2
& $2.54204512690$ & $3.31830860240$
& $0.7867680943$ & $0.6027166969$\\
5  & 10
& $11.2114559400$ & $13.7828975665$
& $0.8919448155$ & $0.7255368439$\\
6  & 54
& $59.5027360545$ & $70.0366541913$
& $0.9075212937$ & $0.7710248387$\\
7  & 362
& $369.426881218$ & $422.519075722$
& $0.9798962079$ & $0.8567660511$\\
8  & 2624
& $2637.67781619$ & $2956.46212868$
& $0.9948144477$ & $0.8875473068$\\
9  & 21321
& $21338.4507262$ & $23562.0882588$
& $0.9991821934$ & $0.9048858389$\\
10 & 193116
& $193143.112716$ & $210823.385455$
& $0.9998596237$ & $0.9160084380$\\
20 & 62465268157574549
& $6.24652681576\,10^{16}$
& $6.50163647266\,10^{16}$
& $1.0000000000^{*}$ & $0.9607622392$\\
50 & $2.64558907486\,10^{62}$
& $2.64558907486\,10^{62}$
& $2.68510533538\,10^{62}$
& $1.0000000000^{*}$ & $0.9852831619$\\
\bottomrule
\end{tabular}
\end{table}

For these cutoffs, the proxy is substantially closer to the
count than the leading asymptotic. At $N=20$ and $N=50$,
respectively,
\[
 1-\frac{\mathcal N_G^+(N)}{P_\Gamma(N)}
 \approx
 1.92193713460\,10^{-15},
 \qquad
 2.15264557444\,10^{-60}.
\]
Thus the rounding in Table~\ref{tab:numerics-comparison}
conceals nonzero differences.

Define
\begin{equation}
\label{eq:numerics-discrepancy-definitions}
 \Delta_\Gamma(N)=\mathcal N_G^+(N)-P_\Gamma(N),
 \qquad
 \Delta_A(N)=\mathcal N_G^+(N)-A_N^{\mathrm{lead}},
 \qquad
 E_N=\frac{\Delta_\Gamma(N)}{F_N\log N}.
\end{equation}
Table~\ref{tab:numerics-discrepancies} uses subtraction
before display rounding. In particular, the large-count
differences cannot be recovered from the rounded
scientific-notation entries of the first table.

\begin{table}[htbp]
\centering
\caption{Signed numerical discrepancies, computed from
unrounded records. These are high-precision estimates,
not interval enclosures.}
\label{tab:numerics-discrepancies}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrr@{}}
\toprule
$N$ & $\Delta_\Gamma(N)$ & $\Delta_A(N)$ & $E_N$\\
\midrule
4  & $-0.542045126897$
   & $-1.31830860240$
   & $-0.260668605504$\\
5  & $-1.21145593995$
   & $-3.78289756652$
   & $-0.156816645244$\\
6  & $-5.50273605453$
   & $-16.0366541913$
   & $-0.153556773357$\\
7  & $-7.42688121790$
   & $-60.5190757220$
   & $-0.0371064355944$\\
8  & $-13.6778161878$
   & $-332.462128679$
   & $-0.0104406971346$\\
9  & $-17.4507261516$
   & $-2241.08825878$
   & $-0.00177280529869$\\
10 & $-27.1127155030$
   & $-17707.3854545$
   & $-0.000324484753428$\\
20 & $-120.054318495$
   & $-2.55109656898\,10^{15}$
   & $-6.58885822904\,10^{-15}$\\
50 & $-569.501561380$
   & $-3.95162605158\,10^{60}$
   & $-1.19662660720\,10^{-59}$\\
\bottomrule
\end{tabular}
\end{table}

The two largest proxy discrepancies are numerically
\[
 \Delta_\Gamma(20)
 \approx-120.054318495024659385,
 \qquad
 \Delta_\Gamma(50)
 \approx-569.501561379714370849.
\]
At $N=50$, the observed difference between the
$140$- and $180$-digit proxy evaluations was approximately
$1.07\,10^{-77}$, while the evaluated omitted-tail bound
was approximately $7.94\,10^{-61}$. These diagnostics
support the displayed precision but do not turn the proxy
calculation into an interval certificate.

The small observed proxy errors are striking finite
comparisons. They establish neither a polynomial error
bound nor a secondary asymptotic term. The analytical
results of Section~\ref{sec:asymptotic-zero-distribution} do not depend on these experiments.

\subsection{A finite Wilson-deformation comparison}

A separate numerical experiment generated upper endpoints
by Wilson deformation through cutoff $N=8$.
Table~\ref{tab:numerics-principal-generation} compares these endpoints with the complete upper
non-real counts, obtained by removing the real-prime
weight from $\mathcal N_G^+(N)$.

Generation by Wilson deformation and verification by
normal continuation are distinct procedures.
Separate numerical normal continuation was performed
for the $100$ upper endpoints through $N=7$, with no
failures. It was not performed for the additional
$527$ endpoints generated between cutoffs $7$ and $8$.

\begin{table}[htbp]
\centering
\caption{Complete upper non-real counts and
Wilson-deformation-generated upper endpoints.
Real prime zeros are excluded from both columns.
The generated counts are numerical results, not
certified finite corridor-exhaustion or original
Family counts. Separate normal continuation was
verified for the first $100$ endpoints only.}
\label{tab:numerics-principal-generation}
\small
\begin{tabular}{@{}rrr@{}}
\toprule
$N$ & $\mathcal N_G^+(N)-\pi(N)+1$
& Wilson-deformation-generated endpoints\\
\midrule
4 & 1    & 0\\
5 & 8    & 3\\
6 & 52   & 18\\
7 & 359  & 100\\
8 & 2621 & 627\\
\bottomrule
\end{tabular}
\end{table}

The generated endpoints illustrate a near-real
population within the complete divisor.
Their finite numerical status must be distinguished
from Theorem~\ref{thm:corridor-exact-count}, whose uniform threshold has not
been made explicit. In particular, the eventual
theorem is not being applied with $K=3$.
Neither Wilson deformation nor the finite normal
continuation checks establish an original Type
or Family assignment.

Theorem~\ref{thm:distribution-height-law} concerns the
complete divisor. No empirical height histogram is
asserted here: the Gaussian amplitude approximation
and an empirical distribution of actual zero locations
are different numerical objects.

\subsection{Further questions}

\paragraph{Sharper proxy errors.}
The proved remainder
\[
 \mathcal N_G^+(N)-P_\Gamma(N)=O(F_N\log N)
\]
leaves considerable room between the theorem and the
displayed examples. Can the initial phase levels,
low-height divisor and boundary crossings be counted
more precisely to obtain $O(F_N)$, or a smaller
remainder? A secondary term would require such analysis,
rather than an extrapolation from the small signed
differences in Table~\ref{tab:numerics-discrepancies}.

\paragraph{Finer statistics and effective geometry.}
The half-normal law describes a global height
distribution. Local spacings and correlations require
additional information about neighbouring integer
preimages and logarithmic branches. Effective thresholds
for the matching estimates, simplicity conclusions and
principal-corridor geometry would also clarify the range
in which quantitative asymptotics become useful.
The finite counts above do not supply those thresholds.

\paragraph{Original classification.}
Section~\ref{sec:principal-wilson-corridor} defines and counts the principal divisor
analytically. Its eventual coincidence with the original
Family $(-i)$ remains open in both directions: principal
normal endpoints must retain that assignment, and all
sufficiently far-right zeros with that assignment must
be shown to lie in the principal corridor. Neither
the complete counting asymptotic nor its numerical
verification resolves this classification question.

\section*{AI Declaration}

Extended conversations with OpenAI's ChatGPT, including its Work Mode, contributed substantially to the mathematical investigation and preparation of this article. AI assistance included symbolic and numerical experimentation, the development and testing of conjectures, the formulation and refinement of proof strategies and mathematical arguments, and the drafting and editing of the manuscript. In particular, these interactions contributed to the phase-straightening construction, the inverse-Gamma approach to complete zero counting, the derivation of the Gaussian height laws, and the investigation of the principal Wilson corridor.

AI-generated arguments, calculations and proposed results were examined and revised during the research process. The author directed the investigation, selected and interpreted the mathematical results, and retains responsibility for the accuracy of the proofs, the computational evidence and the final claims of the article. AI assistance is not presented as a substitute for mathematical verification.

Wolfram Mathematica was used extensively for symbolic and numerical experimentation, high-precision computations and the preparation of the figures. The validated finite zero counts reported in Section \ref{sec:numerical-examples} were computed using Python with python-flint and Arb interval arithmetic.


\begin{thebibliography}{9}

\bibitem{Conway}
J.~B.~Conway,
\emph{Functions of One Complex Variable I},
second edition,
Graduate Texts in Mathematics, vol.~11,
Springer-Verlag, New York, 1978.

\bibitem{Agno}
Agno (MathOverflow username),
\emph{Wilson's theorem and the Zeta function},
MathOverflow, question 72255, 6 August 2011.
\url{https://mathoverflow.net/questions/72255}.

\bibitem{GuninskiMO}
G. Guninski (MathOverflow username joro),
\emph{Are the twin primes the only positive double
zeros of this real function?},
MathOverflow, question 141666, 9 September 2013,
with an addition dated 14 September 2014.
\url{https://mathoverflow.net/questions/141666}.

\bibitem{GuninskiNote}
G. Guninski and S. Guninski,
\emph{Note: simple real function with zeros greater
than one the primes},
version 1.3, 6 February 2023
(initial revision 28 January 2023).
\url{https://www.researchgate.net/publication/367520640}.

\bibitem{HambletonGoodspeed}
S. A. Hambleton,
\emph{The Goodspeed Function: Classification, Left-Tail Geometry, and Arithmetic Nodal Waves},
preprint, 2026. \url{https://hexagonmath.org/2611.00970v1} 

\bibitem{JohanssonArb}
F.~Johansson,
\emph{Arb: efficient arbitrary-precision midpoint-radius
interval arithmetic},
IEEE Transactions on Computers \textbf{66} (2017),
no.~8, 1281--1292.
\url{https://doi.org/10.1109/TC.2017.2690633}

\bibitem{DLMF}
National Institute of Standards and Technology,
\emph{Digital Library of Mathematical Functions},
Chapter~5, Sections~5.8, 5.9 and~5.15,
\url{https://dlmf.nist.gov/5}





\end{thebibliography}
\end{document}